\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=15pt]{geometry}
\usepackage{tikz}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,tabularx,enumitem,xcolor}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,91,89}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Hard Rank Comparisons at Slice Rank One},pdfauthor={David Ganz},pdfsubject={Exact degrees and sparse lower bounds in Polynomial Calculus},pdfkeywords={slice rank, matrix rank, proof complexity, tensor isomorphism}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\setlist{leftmargin=*,itemsep=3pt}
\title{\bfseries Hard Rank Comparisons at Slice Rank One\\[5pt]
\large Exact degrees and sparse lower bounds in Polynomial Calculus}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Gaussian elimination decides isomorphism of three-tensors of slice
rank one and constructs an isomorphism whenever one exists. In
each fixed positive characteristic, explicit pairs supported on a
single diagonal matrix slice nevertheless require degree $\Theta(n)$
and at least $2^{\Omega(n)}$ monomial occurrences in Polynomial
Calculus, where $n$ is the side length. The lower bounds survive
the field equations over every fixed finite field. We determine
the minimum degree for every negative pair of slice rank one
without field equations and also with them over fields of order
greater than two. In characteristic zero the answer is always four. In characteristic
$p>0$ without field equations, the worst-case degree divided by $n$
has lower and upper limits $2/(p+4)$ and $2/5$.

The proof uses weighted partial matchings to compute the cost of two
rectangular matrices being mutual inverses. This also gives exact
degrees for quiver isomorphism and, outside characteristic two,
geometric matrix congruence. A separate parity construction gives
exponential sparse lower bounds for unrestricted three-tensors in
characteristic zero. Over odd finite fields we obtain randomized
fixed-parameter search and a degree bound $O(q(n+(s+1)^4))$ when
one input has slice rank at most $s$. We also give Nullstellensatz
bounds for small flattening ranks and for a typical source against
every target. In characteristic zero four graph encodings admit
bounded-degree simulations in both directions.
\end{abstract}

\section{Introduction}

Consider two lists of matrices. The first list starts with a
diagonal projection of rank $4u$, the second with one of rank $3u$.
Every other matrix in both lists is zero. Counting the ones gives the two ranks. Changing
bases on rows, columns and the list itself preserves the maximum
rank in each span, so the lists cannot be equivalent. How much work does it take
to deduce their inequivalence from the equations for the three
changes of basis?

Let $u$ be a large power of the characteristic and take all three
dimensions to be $7u$. Without field equations the least possible degree
is $2u$. No choice of degree avoids an exponential number of
monomials. Yet if the characteristic does not divide $u$, the
degree drops to four. All these statements use the same cubic action
and two-sided inverse equations. The matrices are already in rank
normal form.

\subsection{The comparison law}

A slice is a product of a vector in one mode with a matrix in the other
two. Its distinguished vector can occur in any mode. Slice rank is the
minimum number of such summands, allowing different modes in the same
sum. For two nonzero single slices sharing the distinguished mode,
write $a,b$ for their matrix ranks and $m,n$ for the matrix dimensions.
Suppose $a\ne b$. Define
\[
 h=\min\{a,b,m-a,m-b,n-a,n-b\},\qquad
 w=\begin{cases}
 p^{v_p(|a-b|)} &\text{in characteristic }p>0,\\
 1 &\text{in characteristic zero}.
 \end{cases}
\]
Here $v_p$ is the exponent of $p$ in a positive integer.
Our main formula, Theorem~\ref{thm:oneexact}, is
\[
                 \max\{4,\min\{h+2,2w\}\}.
\]
The three quantities have different origins. Degree four is the first
degree at which multiplying an action equation can eliminate a change
of basis. The parameter $h$ measures the smallest side of an inverse
problem on an image or a complementary space. Finally $w$ is the
first order at which the coefficients of $(1+z)^a$ and $(1+z)^b$
differ in the field. Each of these mechanisms can determine the answer.
Optimizing over the ranks gives a piecewise formula with a jump
in the maximizing rank gap between successive powers of $p$
(Corollary~\ref{cor:envelope} and Figure~\ref{fig:profile}).

\begin{table}[ht]
\centering
\caption{Single slices with $24$ by $24$ matrices in characteristic
three. The same comparison applies with the ternary field equations.}
\label{tab:example}
\begin{tabular}{@{}rrrrl@{}}
\toprule
$a$ & $b$ & $h$ & $w$ & Minimum degree\\
\midrule
12 & 11 & 11 & 1 & 4\\
12 & 9  & 9  & 3 & 6\\
12 & 3  & 3  & 9 & 5\\
15 & 6  & 6  & 9 & 8\\
\bottomrule
\end{tabular}
\end{table}

Theorem~\ref{thm:onesparse} gives the size separation. Over a fixed
finite field one may impose all coordinate field equations. The
two-element field needs special care because the only nonzero scalar
is one. Corollary~\ref{cor:binaryexact} gives an exact binary family
by replacing scalar weights with three-dimensional multiplication
matrices. We leave the general binary degree formula with field
equations open.

\subsection{From a rank test to a diagram of spaces}

A rank comparison produces rectangular matrices $P,Q$ satisfying
both $PQ=I$ and $QP=I$. Their sizes differ. In the lower bound
we give each possible matched entry an independent weight.
Each edge with a nontrivial weight costs one variable in the
simplest construction. An edge with cancelled weight costs two.
Keeping the two costs separate allows the argument to survive
cancellation of top-degree terms. This is why we obtain a formula
for ordinary Polynomial Calculus, where a derived line can be
multiplied again at its actual degree.

The same rectangular equations occur on multiplicity spaces in
linear representation theory. Theorem~\ref{thm:quiverdegree}
determines the exact degree for a finite diagram of linear maps.
For conjugacy one reads the answer from Jordan data, with an
additional degree-two test involving minimal polynomials and
algebraic multiplicities. In the presence of a bilinear form,
duality can pair two types or impose a form on a single multiplicity
space. Theorem~\ref{thm:congruencedegree} treats this distinction
for arbitrary square matrices in characteristic different from two.

A second use of diagrams is algorithmic. Suppose a trilinear form
vanishes on a product of three large subspaces. Changes of basis
on their small quotients are cheap to enumerate. A lift of a quotient
map can still involve linearly many unknown entries. We encode
\emph{all} such lifts in a diagram by dividing a homogenized cubic
by one scalar variable. The resulting quadratic forms give both
a search algorithm and a degree bound (Theorem~\ref{thm:slice}).
The diagram itself can have a large vertex. What matters for
degree is that every summand is detected at a small vertex.

\subsection{Which rank is small?}

Small ordinary tensor rank or border rank forces small flattening
ranks. Small slice rank does not. For example, take the direct sum
of one full-rank matrix slice in each of the three orientations.
All three flattening ranks can grow, although three slices suffice.
In a third direction one might bound the ranks of the individual
matrices in the span of the slices. The following results distinguish
the hypotheses. Here $n$ denotes the largest side and finite-field
proof bounds include field equations.

\begin{itemize}
\item A bound $r$ on all flattening ranks gives Nullstellensatz degree
at most $(q-1)r^2+4r+24$ over $\mathbb F_q$
(Theorem~\ref{thm:flat}). At fixed positive characteristic the
single-slice examples already require degree linear in ordinary
rank and in border rank. In fact their matrix flattenings certify
that both ranks are the matrix rank.
\item A deterministic test accepts a uniform cubic source of side
$n$ with probability at least $1-q^{-2n\lfloor n/2\rfloor}$.
Every nonisomorphic target then has a Nullstellensatz certificate
of degree $O(qn)$ (Theorem~\ref{thm:typical}). The target may
depend on the source.
\item Even when all matrices in one slice space have rank at most
$2b$ and the tensor has slice rank exactly $2b$, isomorphism
can encode arbitrary tensor isomorphism with largest output side
of order $b^{k+1}$ for any fixed integer $k\ge 1$
(Theorem~\ref{thm:low}). In odd characteristic and for $k\ge3$
the resulting family has linear degree in its \emph{output} side.
\end{itemize}

The first two bounds use the cost of specifying a few slices and the
dimension lost when an endomorphism of that tuple must extend to the
whole tensor. This gives a second route to small degree, independent
of finding a small slice decomposition.

\subsection{Context}

The one-sided rank equations, Boolean matching equations and
two-sided inverse equations have different proof complexities.
Galesi, Grochow, Pitassi and She \cite{GGPS} study the cubic
encoding of tensor isomorphism and the role of inverse axioms.
Their Proposition~3.1 gives a low-degree trace argument for
matrix equivalence when the characteristic does not divide
the rank difference. Their support compression and reductions
from parity constraints are also relevant here. We use a
monomial projection for the latter to control sparse size
(Section~\ref{sec:parity}).

Riis \cite{Riis} develops an integral reduction for partial matchings
and a rectangle obstruction in positive characteristic. We use the
square reduction and explain the endpoint needed for our degree
formula. The sparse bound uses a random partial matching to remove
large supports from an entire proof. Garl\'ik, Gryaznov, Ren and
Tzameret \cite{GGRT} prove exponential PCR size lower bounds for
weak rank encodings over the binary field. Kunisky and Yu \cite{KY}
study exact degrees for real sum-of-squares proofs of linear-algebraic
principles. Here both inverse identities are available and the
proof rules are those of ordinary Polynomial Calculus.

For the algorithmic part we use isometry of matrix tuples
\cite{IQ}, and for comparison with unrestricted isomorphism we
use reductions to alternating matrix spaces \cite{GQ}.
The use of a small tuple in average-case tests has a precedent
in \cite{GQT}. Our typical-source assertion concerns degree and
quantifies over all targets after the source has been chosen. Appendix~\ref{sec:graphs} compares
four encodings of graph isomorphism. Its main step is to recover
the maps on the original spaces after the addition of the identity
blocks that remove the partitions of a tensor. In particular a single family of graph
pairs gives linear degree lower bounds in the graph order for
all four encodings (Corollary~\ref{cor:graphtransfer}).

\section{Equations and proof measures}\label{sec:prelim}

All tensor modes are distinguished. If $A,B$ have the same positive
side lengths, write $X,Y,Z$ for square matrices of independent
variables of the respective sizes. The action equations are
\begin{equation}\label{eq:action}
 \sum_{i,j,k} X_{ui}Y_{vj}Z_{wk}A_{ijk}=B_{uvw}
 \qquad\text{for every }u,v,w .
\end{equation}
Each matrix has an independent named inverse, with both
$X\bar X=I$ and $\bar X X=I$, and likewise for the others.
Over $\mathbb F_q$ we explicitly indicate when $z^q-z=0$
is included for every variable $z$. With these equations, the
solutions over the algebraic closure are precisely the solutions
over $\mathbb F_q$. Without them a refutation requires nonisomorphism even
over the algebraic closure, which we call geometric nonisomorphism.
All assertions about binary tensors concern entries in $\{0,1\}$.

We write an equation as the polynomial obtained by subtracting its
right side. Ordinary Polynomial Calculus (PC) derives linear
combinations of two lines over the coefficient field and products
of a line by one variable \cite{CEI}. A refutation ends with $1$.
Degree is the maximum total degree of an actual line, including
each axiom used. Sparse size counts monomial occurrences with
nonzero coefficient summed over lines, after collecting terms in
each line. We do not charge for unused axioms. A Nullstellensatz
certificate of degree $D$ is an identity
$1=\sum_i h_i f_i$ with $f_i$ input polynomials and
$\deg(h_i f_i)\le D$ for all nonzero products. Expanding the
multipliers gives a PC proof within that degree. Conversely, a
low-degree PC derivation need not give a certificate of the same
degree, since its intermediate lines may undergo degree falls.

In polynomial identities below, multiplication by a polynomial
means expansion into monomials, successive variable multiplications
and linear combinations. A derived equation may be reused at its
actual degree. For certificates we instead charge the degree of
each substituted product. A substitution of variables by affine
linear forms simulates PC in the same degree, allowing for the
cost of deriving the substituted axioms. A substitution by
constants or single variables also preserves sparsity up to the
cost of those axioms. We distinguish the two operations because
a dense change of basis can expand a monomial into many terms.

A flattening is the linear map from the dual of one factor to
the tensor product of the other two defined by contraction.
Transposing gives the equivalent convention with the selected
factor as codomain. A tensor is concise if its support in every
factor is the full factor. Ordinary rank counts simple summands.
Border rank is measured by Zariski closure over an algebraic
closure. Throughout, TI denotes the decision problem for the
action in \eqref{eq:action}. Algorithms on finite fields use
explicit input arrays, with field arithmetic in a standard
finite-field representation.

\section{The cost of two rectangular inverses}\label{sec:exactlinear}

The inverse and representation formulas in this section use no field equations. Thus, over a nonclosed field, a refutation rules out even geometric solutions. We retain both inverse identities throughout. The distinction between forward and reverse intertwining equations matters at degree two.

For unequal nonnegative integers $a,b$, write $r=\min(a,b)$, $s=\max(a,b)$. Define
\[
 \delta_F(a,b)=
 \begin{cases}
  0 & r=0,\\
  2 & r>0,\quad \operatorname{char}F=0,\\
  \min\{r+2,\,2p^{v_p(s-r)}\} & r>0,\quad\operatorname{char}F=p>0 .
 \end{cases}
\]
The zero value records an actual constant equation. A constant obtained by projection from another system may cost more.

\subsection{Two-sided rectangles}

\begin{theorem}\label{thm:rectdegree}
For matrices of indeterminates $P$ of size $s\times r$ and $Q$ of size $r\times s$, with $r<s$, the minimum ordinary PC refutation degree of
\[
 PQ=I_s,\qquad QP=I_r
\]
is $\delta_F(r,s)$. The answer is unchanged if $Q$ is replaced throughout by $P^{\mathsf T}$.
\end{theorem}

We specify the precise extension property used in the lower bound. A design of order $j$ on an $R\times S$ board is an $F$-valued function on matchings of size at most $j$, extended by zero to conflicting edge sets. At every matching of size below $j$, summing its value after adjoining one edge in a fixed row gives its original value. The same holds in each column. Adjoining uses set union.

\begin{lemma}\label{lem:boardendpoint}
Suppose $0\le R<S$, the characteristic is $p>0$, $h$ is a power of $p$ dividing $S-R$, $j<h$, and $2j-1\le R$. There is a design of order $j$ with empty value one. If $j>0$, every design of order $j-1$ extends to order $j$.
\end{lemma}
\begin{proof}
We use the integral terminal-coordinate reduction of Riis \cite[Sections~14.1--14.4]{Riis}. We give the endpoint detail since replacing $2j-1$ by $2j$ here would lose one degree in the theorem. In that reduction matchings are expressed as integral linear combinations of terminal matchings of at most the original size. The identities hold on every design, and on the full square the coefficient functions of terminal matchings are themselves designs, taking Kronecker delta values on terminal inputs. These are the unrestricted reduction and square results of Sections 14.1--14.2.

For clarity, the stable-range use in the passage to a rectangle is as follows. Append $S-R$ rows to make a square. A failed row prefix of length $b$ in a reduction of a matching $M$ satisfies
\[
 b < \text{longest increasing chain length in }M_{\le b}
       +|\operatorname{rows}(M_{\le b})|\le 2j.
\]
Consequently $b\le 2j-1\le R$. Even a failure at $R$ uses only old rows. Thus the signed-history argument of Riis, equation (65), applies unchanged. Indeed, for an unused column of a matching of size below $j$, mark an insertion in an appended row. In a row rewrite track a surviving edge by its column, and in a column rewrite by its row. No row rewrite moves an edge already on an appended row, and a column rewrite retains its row or deletes it. Each original edge therefore visits at most one appended row. The set of appended rows ever visited has size between one and $j$, including the initial mark. Increasing renaming of these rows, fixing all old rows, preserves the selected row prefixes, column chain tests, tie breaking and signs. Hence for any old terminal output the sum of omitted coefficients in the column recurrence is
$\sum_{i=1}^j c_i\binom{S-R}{i}$ for integers $c_i$. It vanishes since $(1+z)^{S-R}=(1+z^h)^{(S-R)/h}$ in $F[z]$. Occupied columns give no omitted terms, and row recurrences are unchanged.

Old terminal inputs stay terminal on the square. Restricting the square coefficient functions for old terminal outputs thus gives designs with the same delta values. The empty coordinate gives normalization. For extension, weight these functions for terminal sets of size at most $j-1$ by their old design values. Agreement on all smaller matchings follows from the integral reduction. Order zero is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rectdegree}]
The case $r=0$ is immediate. Work first with independent matrices. In characteristic zero the trace difference suffices. In positive characteristic put $h=p^{v_p(s-r)}$. The coefficients of $z^h$ in $(1+z)^s$ and $(1+z)^r$ differ. By Cauchy--Binet the corresponding coefficients of $\det(I+zPQ)$ and $\det(I+zQP)$ agree identically. Telescoping the entries of each expanded principal minor against the identity costs degree at most $2h$.

For a second upper bound descend from the vacuous vanishing of the $(r+1)$-minors of $P$. Given vanishing $(k+1)$-minors, take $k+1$ rows and $k$ columns. Their signed row $v$ of $k$-cofactors, extended by zeros, satisfies $vP=0$ by expansion, including the repeated-column identities. Combining $(vP)Q=0$ with $v(PQ-I)=0$ gives $v=0$ in degree at most $k+2$. Every $k$-minor occurs because there is a spare row. At $k=0$ this yields one. All these polynomial multipliers expand into successive variable multiplications and linear combinations. The bounds survive $Q=P^{\mathsf T}$.

It suffices to prove the lower bound for the transpose system since identifying variables cannot increase degree. No nonzero input has degree below two. In characteristic $p>0$ fix $2\le D<\min(r+2,2h)$. Index the variables by edges $e$ of the $r\times s$ board. Substitute $P_{ij}=t_e x_e$ for $e=(j,i)$. Use commuting involutions $t_e$ in the group algebra of a product of cyclic groups of order two, tensored with the quotient by $x_e^2=x_e$ and $x_e x_f=0$ on conflicting edges. The products $t_S x_T$ for edge sets $S$ and matchings $T$ are a basis. For the $x$ part this follows by evaluation on matchings and triangular inversion. The group basis works even in characteristic two.

In the image through degree $d\le D$, a fixed parity set $S$ is a matching, and its component has basis
\[
  t_S x_S x_U,\qquad |U|\le j_d(S)=\lfloor(d-|S|)/2\rfloor,
\]
with $U$ a matching off the endpoints of $S$. Indeed each additional edge costs two copies and these costs suffice. Within each component let $K_d$ consist of coefficient lists annihilating all designs of order $j_d(S)$ on that remaining board, and take the direct sum. The lemma applies since
$2j_d(S)-1\le r-|S|$ and $j_d(S)<h$. Extension and restriction give
\[
 K_D\cap\operatorname{image}(\deg\le D-1)=K_{D-1}.
\]
This intersection is needed when lines of maximal degree cancel.

Multiplication by $t_e x_e$ sends $K_{D-1}$ into $K_D$. A conflict with $S$ gives zero. Adding a new parity edge removes its endpoints from the board with unchanged residual budget. Pull each design back by forcing $e$ present, assigning zero to conflicts and otherwise deleting $e$ if present before evaluation. The recurrences persist, including at the forced endpoints. Cancelling an existing parity edge restores its endpoints and raises the residual budget by one. The pullback then evaluates $U$ at $U\cup\{e\}$, again preserving the recurrences. These pullbacks are precisely dual to multiplication on the displayed bases.

Off-diagonal inputs vanish and diagonal inputs give the row and column recurrences at the empty set. Every legal multiplication of a nonzero line starts with actual degree at most $D-1$. The intersection property therefore keeps every proof line in $K_D$ after substitution. The constant one is excluded by normalization.
\end{proof}

The proof of the rectangular formula separates the obstruction from
its use in a larger system. We apply it first to the simplest
three-way arrays. Section~\ref{sec:representations} will then
recover the same rectangles on multiplicity spaces.

\section{Exact degree and sparse size at slice rank one}
\label{sec:one}

A nonzero three-tensor has slice rank one if some mode flattening has rank one. Call such a mode a \emph{singleton mode}. With the singleton mode last, the tensor is $A\otimes z$, with $A$ a nonzero matrix and $z$ a nonzero vector. Its other two flattening ranks and its ordinary tensor rank all equal $\operatorname{rank} A$. The last assertion follows by writing $A$ as a sum of rank-one matrices using a rank factorization and using either of the other flattenings for the reverse inequality. A pure tensor has three singleton modes. Every other tensor of slice rank one has exactly one.

On this class, equality of the three ordered flattening ranks characterizes isomorphism. Indeed, choose a common singleton mode, send the two nonzero vectors to the first basis vector, and reduce the two matrices to rectangular diagonal form by independent row and column operations. This gives a deterministic polynomial-time decision and search procedure by elimination. Over arbitrary fields the complexity here counts field operations. For a fixed finite field it also gives polynomial bit complexity.

\begin{theorem}[Degree at slice rank one]\label{thm:oneexact}
Consider two nonisomorphic tensors of slice rank one of the same format, with literal cubic action equations and both inverse identities in each mode. Use no field axioms, or include them over a finite field of order greater than two. If the singleton modes are disjoint, the minimum ordinary PC degree is four. Otherwise choose a common singleton mode, let $m,n$ be the other two dimensions, and let $a,b$ be the two matrix ranks. Put
\[
 h=\min\{a,b,m-a,m-b,n-a,n-b\},\qquad
 w=\begin{cases}
 1&\text{in characteristic zero},\\
 p^{v_p(|a-b|)}&\text{in characteristic }p>0.
 \end{cases}
\]
The exact degree is
\[
 \boxed{\ \max\{4,\min\{h+2,2w\}\}\ }. 
\]
With field axioms over $\mathbb F_2$ the stated upper bounds still hold.
\end{theorem}

\begin{proof}
Independent changes of input bases give invertible homogeneous linear substitutions on the forward and inverse matrices. They carry inverse and action equations into linear combinations of the corresponding equations. The same holds for field equations by Frobenius linearity. Thus degree is invariant. This observation concerns degree only.

\paragraph{Why a cubic equation must be multiplied.}
Below degree four no multiplication can be applied directly to a nonzero cubic line. In fact no multiplication of a lower-degree consequence can exploit the action equations either. Evaluate on all invertible triples with genuine inverses. Work over the algebraic closure if there are no field axioms and over the given field otherwise. Every line of degree at most three in such a proof restricts to a constant linear combination of the action residuals. To verify this by induction, suppose a line of degree at most two has this property. Scale each forward matrix independently by a nonzero scalar and its inverse by the reciprocal. Each monomial of degree at most two omits a mode, and so has zero mixed difference when each of the three scalars varies between $1$ and a fixed $\lambda\ne0,1$. For the action combination, the mixed difference is $(\lambda-1)^3$ times the same combination of the transported tensor coefficients. These transported tensors span the whole tensor space. Indeed invertible matrices span each matrix space by elementary transvections and invertible diagonal changes, and matrix units in three slots isolate any nonzero source coefficient and move it to any position. Consequently all the combination coefficients vanish. The lower-degree line vanishes on all the triples, and so does any variable multiple. This proves the induction, since all other input equations vanish there. Applying the same argument to the constant one excludes a refutation in degree three.

\paragraph{Disjoint singleton modes.}
Relabel modes simultaneously so that the source is $A\otimes e_1$ and the target is $e_1\otimes B$, with $\operatorname{rank} B\ge2$. Multiplication by $\bar X$ and cancellation of $\bar X X$ give in degree four
\[
 u_{ij} Z_{k1}=\bar X_{i1}B_{jk},\qquad
 u_{ij}=\sum_v A_{iv}Y_{jv}.
\]
Cross-multiply the equations for $k$ and $\ell$ by $Z_{\ell1}$ and $Z_{k1}$ respectively, then subtract. Thus the vector with entries $\bar X_{i1}Z_{k1}$ is constrained by all the linear equations for being parallel to each nonzero row of $B$. Two independent rows force that vector to be zero by linear combinations. Contraction with the first row of $\bar Z$ yields $\bar X_{i1}=0$ for every $i$, contradicting $X\bar X=I$ in degree at most four.

\paragraph{Common singleton mode.}
Use $A\otimes e_1,B\otimes e_1$ with $A,B$ rectangular diagonal matrices having initial strings of $a,b$ ones respectively. The equations are
\[
 Z_{k1} X A Y^{\mathsf T}=\delta_{k1} B.
\]
Contracting with the first row of $\bar Z$ gives $X A Y^{\mathsf T}=\bar Z_{11} B$ in degree four. Right multiplication by $\bar Y^{\mathsf T}$ now yields $X A=\bar Z_{11} B\bar Y^{\mathsf T}$. Direct left multiplication of the $k=1$ equations by $\bar X$ gives $Z_{11} A Y^{\mathsf T}=\bar X B$, also in degree four. In particular
\[
 X_{ij}=0\quad(i>b,\ j\le a),\qquad
 \bar X_{ij}=0\quad(i>a,\ j\le b).
\]
Transpose the matrix equations and exchange $X,Y$ to obtain the same constraints on $Y,\bar Y$. Hence the first diagonal blocks of $X,\bar X$ are two-sided rectangular inverses of sizes $b$ by $a$ and $a$ by $b$. Their last diagonal blocks give the complementary sizes $m-b,m-a$. The other mode likewise gives $b,a$ and $n-b,n-a$. Each assertion follows by dropping terms containing a derived zero entry from the two inverse equations. If a smaller size is zero we already have a contradiction. Otherwise Theorem~\ref{thm:rectdegree} on the pair with smaller side $h$ gives the upper bound. All intermediate equations of low degree can be reused at their actual degree.

Conversely let $h>0$, $g=|a-b|$, and start with one formal pair of rectangular inverses of sides $h,h+g$. For every required size pair above, use the same pair in the appropriate order enlarged by a common identity block, with zeros off the blocks. Choose the first blocks of $X,\bar X$ to be $P,Q$, respectively, and those of $Y,\bar Y$ to be $Q^{\mathsf T},P^{\mathsf T}$. Use the complementary pairs as last blocks, with both off-diagonal blocks zero. Set $Z=\bar Z=I$. Every inverse equation projects to zero or an inverse equation of the starting pair. The only nontrivial action block asks for $PQ=I_b$, also a projected inverse identity. Field equations, if present, project to field equations or zero. This variable and constant substitution preserves degree bounds and gives the reverse inequality by the rectangular degree law.

\paragraph{Finite-field detail for the reverse inequality.}
The two-sided rectangular lower bound used here still holds with field equations over $F$ of order $Q_0>2$. In the weighted matching proof of Theorem~\ref{thm:rectdegree}, replace the order-two edge weights by weights in $\mathbb Z/(Q_0-1)$. Use the group algebra on one independent cyclic generator $t_e$ per edge, sending the paired entries of the two rectangular matrices to $x_e t_e$ and $x_e t_e^{-1}$ respectively. The images $x_e t_e^{\pm1}$ satisfy the field equations since $x_e$ is idempotent. Residue monomials are a basis of this group algebra. The cost of a nonzero weight is now its least absolute representative, while an occupied edge of weight zero still costs exactly two since $Q_0-1\ge2$. Thus at total degree $d$, a weight vector of cost $c$ supported on a matching leaves the same complementary matching budget $\lfloor(d-c)/2\rfloor$. The extension of design functionals through degree falls works separately for each residue vector. In multiplication by one variable, a new support edge costs one and a disappearing edge releases one unit of cost. The forcing and insertion arguments are therefore unchanged. When a weight stays nonzero its cost changes by at most one, so the residual budget cannot decrease as $d$ increases by one. These are all possible transitions, and the invariant still excludes one. This also explains the exception in the statement for the binary field.
\end{proof}

The same comparison works against an arbitrary target when the source has slice rank one. In the singleton mode of the source the transported slices are all scalar multiples of one matrix. Cross-multiplying two of the original equations by the corresponding third-mode entries and subtracting forces $Z_{k1}=0$ for all $k$ if the target has two independent slices in that mode. This takes degree four and contradicts invertibility. A zero target is refuted in degree at most six by applying the three inverse matrices. Thus a promise on just the source suffices for the linear upper bound.

\subsection{The sharp worst-case degree oscillates}

The exact comparison law has a consequence even when one discards
the ranks of the two slices and retains only their common side.
For a fixed field of characteristic $p>0$, let $D_p(n)$ be the
largest minimum degree over nonisomorphic pairs of slice rank one
in format $n\times n\times n$, without field equations. The
following result holds unchanged with field equations if the
field is finite of order greater than two.

\begin{corollary}\label{cor:envelope}
For $n\ge2$,
\[
 D_p(n)=\max\left\{4,\
   \max_{\substack{u=p^j<n\\ j\ge0}}
   \min\left(2u,\left\lfloor\frac{n-u}{2}\right\rfloor+2\right)
                       \right\}.
\]
In particular
\[
 \liminf_{n\to\infty}\frac{D_p(n)}n=\frac{2}{p+4},
 \qquad
 \limsup_{n\to\infty}\frac{D_p(n)}n=\frac{2}{5} .
\]
\end{corollary}
\begin{proof}
For a rank gap $g>0$, the smaller rank and the larger corank
sum to $n-g$. Hence $h\le\lfloor(n-g)/2\rfloor$. Decreasing $g$
to its largest dividing power $u$ of $p$ preserves $w$ and
only increases the available bound on $h$. With gap $u$ choose
ranks $\lfloor(n-u)/2\rfloor$ and $\lfloor(n-u)/2\rfloor+u$.
These attain the bound unless the first is zero, in which case
the corresponding term cannot beat four. The ranks $1,2$ already
give four.

Choose consecutive powers $u,pu$ with $5u\le n<5pu$.
Among powers at most $u$, the term for $u$ is best and equals
$2u$. Among larger powers the first is best up to an additive
constant, since $(n-v)/2$ decreases in $v$ and $n<5pu$.
If $pu\ge n$ the larger powers are simply absent. Thus uniformly
on this interval
\[
 D_p(n)=\max\{2u,(n-pu)/2\}+O(1).
\]
Writing $t=n/u$, the normalized leading term is $2/t$ until
$t=p+4$ and $(1-p/t)/2$ thereafter. The first decreases and the
second increases. The integer subsequences $n=5u$ and $n=(p+4)u$
attain the limiting extremes.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.85cm,y=.62cm,>=stealth,font=\small]
\draw[->] (0,0)--(11,0) node[right] {$n/u$};
\draw[->] (0,0)--(0,7) node[above] {$D_3(n)/u$};
\draw[black!35,dashed] (2,0)--(2,2) (10,0)--(10,6)--(0,6);
\draw[ink,very thick] (0,2)--(2,2);
\draw[sea,very thick] (2,2)--(10,6);
\fill[ink] (0,2) circle (2pt) (2,2) circle (2pt);
\fill[sea] (10,6) circle (2pt);
\node[below] at (0,0) {$5$};
\node[below] at (2,0) {$7$};
\node[below] at (10,0) {$15$};
\node[left] at (0,2) {$2$};
\node[left] at (0,6) {$6$};
\node[above,ink] at (1,2.1) {gap $u$};
\node[below right,sea] at (6,3.9) {gap $3u$};
\end{tikzpicture}
\caption{The worst-case degree for $5u\le n\le 15u$ in characteristic three. The two segments give the limiting profile as $u$ runs
through powers of three. The vertical error is $O(1/u)$.
The maximizing rank gap changes at $n/u=7$ in the limit.}
\label{fig:profile}
\end{figure}

\subsection{From a rectangle to sparse lower bounds}

We give the size argument without any degree hypothesis on the proof being measured. Its starting point is the ordinary PC obstruction of Riis \cite[Lemma~14.1]{Riis}. We use that obstruction in a restriction argument for the expanded monomial count.

Write $B_{r,s}$ for the equations on an $r$ by $s$ board with entries $x_{ij}$, requiring every row and column sum to be one, $x_{ij}^2=x_{ij}$, and the product of two distinct entries in the same row or column to be zero. Over a field of characteristic $p>0$, Riis's lemma excludes an ordinary PC refutation of degree $D$ or less if
\[
 2D\le\min(r,s),\qquad D<u,\qquad u\mid r-s
\]
for a power $u$ of $p$. Transposition allows either order of the dimensions.

\begin{lemma}\label{lem:onesparse}
For $u\ge3$ a power of the characteristic, every ordinary PC refutation of $B_{4u,3u}$ has at least $(6/5)^{u-1}$ monomial occurrences.
\end{lemma}
\begin{proof}
Choose $u$ rows uniformly without replacement, then match them by a uniform injection into the $3u$ columns. Set the matched entries to one and every other entry incident to a chosen row or matched column to zero. The residual system is $B_{3u,2u}$. In its polynomial ring reduce modulo just the idempotence and collision equations. The normal monomials are the squarefree products on partial matchings. Reduction deletes repetitions and discards collisions. These products are linearly independent modulo the specified equations by evaluation on partial matching indicators, giving the triangular inclusion matrix with diagonal one.

Consider an original monomial supported on a matching of $k$ edges. Given the chosen rows, let $K$ of them meet this matching. Survival requires the prescribed assignments in these $K$ rows, of probability $1/(3u)_K$, where $(b)_j$ denotes a falling factorial. This is at most $\alpha^K$ for $\alpha=1/(2u+1)$. If $I_i$ indicates that the row of the $i$th edge is unchosen, the probability of survival is at most
\[
 \mathbb E\prod_{i=1}^k\big(\alpha+(1-\alpha)I_i\big)
 \ \le\ \big(\alpha+(1-\alpha)3/4\big)^k
 \ \le\ (5/6)^k .
\]
Indeed the probability that any $j$ prescribed rows are unchosen is at most $(3/4)^j$, by sampling without replacement, and the expansion has nonnegative coefficients. Every original collision vanishes after restriction and reduction.

If the size were smaller than claimed, a union bound would give a restriction eliminating every monomial supported on at least $u-1$ distinct edges. All restricted, normalized proof lines would then have degree at most $u-2$. This yields an ordinary proof of degree at most $u-1$ on the residual board. Linear combinations commute with normalization. To simulate multiplication by a retained variable, first multiply the normalized line and then subtract monomial multiples of the collision and idempotence axioms, one term at a time. All these operations stay within degree $u-1$. A variable fixed to a constant requires no multiplication. The initial lines normalize to zero or the remaining row and column equations. Thus the last line one contradicts the cited obstruction with $D=u-1$.
\end{proof}

\begin{theorem}[Separation on a single slice]\label{thm:onesparse}
Fix a positive characteristic $p$. For every sufficiently large $n$ there is an explicit pair of binary $n$ by $n$ by $n$ tensors, each supported on the first slice, for which ordinary PC requires degree $\Theta_p(n)$ and size at least $2^{\Omega_p(n)}$ over every field of that characteristic. Both bounds persist with field equations over any fixed finite field. The same lower bounds hold for a pair of diagonal projections in each of the problems of matrix equivalence, congruence and conjugacy, and for a pair of diagonal three-tensors.
\end{theorem}

\begin{proof}
Take the largest power $u$ of $p$ with $7u\le n$, so $u> n/(7p)$. Set $r=4u$, $s=3u$, and write $A_h=\operatorname{diag}(I_h,0_{n-h})$. Our forms are $A_r\otimes e_1$ and $A_s\otimes e_1$. Their ranks differ. Without field equations, and also with field equations of order greater than two, Theorem~\ref{thm:oneexact} gives degree exactly $2u$ for large $n$.

Put $P=(x_{ij})$ on the $r$ by $s$ board and set
\[
 U=\operatorname{diag}(P^{\mathsf T},P,I_{n-r-s})
\]
with column blocks of sizes $r,s,n-r-s$ and row blocks of sizes $s,r,n-r-s$. Substitute $X=Y=U$, $\bar X=\bar Y=U^{\mathsf T}$ and $Z=\bar Z=I$. The inverse equations require just the two Gram identities of $P$. The only nontrivial action block is $P^{\mathsf T}P=I_s$. Off-diagonal entries are sums of collision equations. On the diagonal subtract idempotence equations and use the corresponding row or column totality. These derivations have degree two. Over a fixed finite field of order $Q_0$ any field axiom projects to zero or to
\[
 x^{Q_0}-x=(x^2-x)(1+x+\cdots+x^{Q_0-2}).
\]
This simulation has degree $Q_0$. Consequently even with binary field axioms degree at least $u$ is necessary for large $n$, by the rectangle obstruction. Degree at most $2u$ follows by ignoring field axioms.

For matrix equivalence the same substitution applies with the third mode omitted. In congruence take just $X=U$ and $\bar X=U^{\mathsf T}$. In conjugacy $UA_r-A_sU$ vanishes identically. For the diagonal tensors $\sum_{i\le h} e_i\otimes e_i\otimes e_i$ with $h=r,s$, use $U$ and its transpose in all three modes. Inside the first $s$ coordinates in each mode the projected action requires
\[
 \sum_{i=1}^{r}x_{ij}x_{ik}x_{i\ell}=\boldsymbol{1}_{j=k=\ell}.
\]
Distinct column indices give multiples of collision equations. Equal indices use $x^3-x=(x+1)(x^2-x)$ and column totality. All other action entries vanish. Thus all the projected axioms cost polynomial size and degree at most $\max(3,Q_0)$ with field axioms, or three without.

Every substitution maps a monomial to a monomial, one or zero. A proof of size $S$ therefore gives a board proof of size at most $S+\operatorname{poly}(n)$ by preparing the distinct projected axioms once and replaying all inferences. Lemma~\ref{lem:onesparse} yields the stated exponential bound. The argument uses the displayed coordinates throughout.
\end{proof}

In particular the lower bound for the tensor problem is exponential in side length, already for slice rank one. In the cubic format it is exponential in the square root of the variable count. It also applies to format $n$ by $n$ by $1$ by retaining only the last mode's first coordinate. For comparison, the general size upper bound on the slice-rank-one class furnished by the degree theorem is $n^{O(n)}$ for sides at most $n$. Indeed the space of polynomials of degree $O(n)$ in $O(n^2)$ variables has dimension $n^{O(n)}$. One may retain independent lines only, reconstructing any needed linear combination from their span by binary additions before a variable multiplication. This costs at most a polynomial in that dimension. In characteristic zero the degree bound four instead gives polynomial size. The positive-characteristic argument settles linear order of degree and excludes subexponential sparse size in the side length, leaving a logarithmic factor in the exponent of these size bounds.

\begin{corollary}[An exact binary family even with field equations]\label{cor:binaryexact}
Let $u$ be a sufficiently large power of two and $n\ge21u$. Over $\mathbb F_2$ the single-slice pair of ranks $12u$ and $9u$ in the same diagonal coordinates has degree exactly $2u$ with or without the binary field equations. Its sparse size is $2^{\Omega(u)}$ or larger.
\end{corollary}

\begin{proof}
The upper bound follows since $v_2(3u)=v_2(u)$. For sparse size use the proof of Theorem~\ref{thm:onesparse}, replacing the $4u$ by $3u$ board matrix $P$ at every use by $P\otimes I_3$. This is still a variable and constant substitution and has the same Gram simulations.

By the block projection of Theorem~\ref{thm:oneexact}, the degree lower bound reduces to the independent two-sided inverse equations of sides $12u,9u$ with binary field equations. Use a matching board of sides $4u,3u$. At each edge $e$ take an independent label $t_e$ ranging over $\mathbb F_8^\times$. Write $M(t)$ for the binary three by three matrix of multiplication by $t$ in a fixed basis. Substitute $x_e M(t_e)$ and $x_e M(t_e^{-1})$ in the corresponding opposite blocks. The labels here are functions on a product of finite sets. Work over $\mathbb F_8$ in the tensor product of this function algebra and the idempotence and collision quotient of the board. All substituted entries are idempotent. Products of opposite blocks give $x_e I_3$ and conflicting edges vanish, so the inverse equations again give only totalities or zero.

For precision, the label functions have monomial basis with exponents modulo seven in every label, by interpolation. Each entry of $M(t)$ is binary linear in $t$, hence an $\mathbb F_8$-linear combination of $t,t^2,t^4$ by the trace pairing. The entries span all three of these powers over $\mathbb F_8$, since one column records the coordinates of a nonzero constant times $t$. The inverse block analogously supplies the three opposite exponents. Thus every nonzero residue has cost one, and an occupied zero residue has cost two. For a weight supported on $S$, the residual matching budget is exactly $\lfloor(d-|S|)/2\rfloor$ in degree $d$. Apply the design invariant of Theorem~\ref{thm:rectdegree} on this smaller board for $D=2u-1$, since $2u-1\le 3u$ and the gap is $u$. Multiplication by a substituted entry is a linear combination of weight shifts on one edge. Introducing and removing an edge use the same two design pullbacks as there. Changing a nonzero residue to another leaves the support fixed and only requires restriction of designs. The intersection argument through degree falls is unchanged. The invariant excludes the constant one and proves the claim.
\end{proof}

\section{A sparse projection from parity constraints}\label{sec:parity}
At slice rank one, characteristic zero permits a trace comparison.
Here we encode an entire graph, so the lower bound needs no rank
gap divisible by the characteristic. The construction uses the
group constraint approach to isomorphism \cite{BG}. Two extra
isolated edges certify a rank condition on the slice space, while
literal indicators keep the witness entries monomial.

\begin{theorem}\label{thm:parity}
Fix a field of characteristic different from two. For every sufficiently
large $n$ there exist geometrically nonisomorphic binary tensors
of format $n\times n\times n$ whose PC refutations require degree
$\Omega(n)$ and sparse size $2^{\Omega(n)}$. Over any fixed finite
field of odd order these conclusions hold also with field equations.
\end{theorem}
\begin{proof}
Use an inconsistent 3-XOR instance on $k$ bits and $m=ck$ clauses for a sufficiently large fixed constant $c$. Assume each clause uses three distinct variables and no underlying triple repeats. The Ben-Sasson--Impagliazzo degree bound \cite{BI} in the form of \cite[Theorem~6.1]{GGPS} supplies instances whose signed PC encoding needs degree $\Omega(k)$ over the working field. At constant clause density, a repeated underlying triple has probability $O(k^{-1})$ by the union bound, and satisfiability has probability at most $2^{k-m}$ for independent uniform right-hand sides.

Let $\ell_{i,0},\ell_{i,1}$ be complementary Boolean literal variables. The Polynomial Calculus with Resolution (PCR) encoding uses their Boolean axioms, the complement axiom $\ell_{i,0}+\ell_{i,1}-1$, and the literal product $\prod_{i\in e}\ell_{i,a_i}$ for each assignment $a$ violating a clause $e$. The product $\ell_{i,0}\ell_{i,1}$ follows by multiplying the complement axiom by $\ell_{i,0}$ and subtracting its Boolean axiom.

The PCR degree is $\Omega(k)$. Substitute $\ell_{i,a}\mapsto(1+(-1)^a y_i)/2$ in the literal encoding. The signed axioms are $y_i^2=1$ and
$\prod_{i\in e} y_i=(-1)^{b_e}$, where $b_e$ is the parity prescribed on $e$. The complement and Boolean axioms can be derived in degree at most 2. For a forbidden assignment $a$ on clause $e$, let $\phi$ be the image of its literal product. The difference $y_i(1+(-1)^{a_i}y_i)/2-(-1)^{a_i}(1+(-1)^{a_i}y_i)/2$ is a scalar multiple of $y_i^2-1$. Consequently $(\prod_{i\in e}y_i)\phi$ is congruent to $(-1)^{\sum_i a_i}\phi$ by an ordinary degree-six derivation. Multiplying the signed clause by $\phi$ gives the opposite sign, so subtraction and scaling derive $\phi$ in degree 6. A multiplication by an affine literal can be simulated by one variable multiplication and linear combination. Thus a PCR proof of degree $D$ yields a signed proof of degree at most $\max(D,6)$. The PCR size--degree tradeoff \cite{ABRW} gives sparse size $2^{\Omega(k)}$, using $2k$ literal variables and axiom degree at most 3.

\paragraph{Parity graphs and monomial witnesses.}

For right-hand sides $d$, construct a graph $G_d$. Each variable $i$ contributes two state vertices $v_i^0,v_i^1$, joined to each other, with five private leaves attached to each state. For each clause $e$, create four vertices $w_e^a$ indexed by labels $a\in\{0,1\}^e$ of parity $d_e$, and join each to $v_i^{a_i}$ for every $i\in e$. Add two separate disjoint edges. Both $G_0$ and $G_b$, with $b$ the instance's right-hand sides, have $N=12k+4m+4$ vertices.

They are isomorphic exactly when the 3-XOR instance is satisfiable. A satisfying assignment flips each state pair, translates the corresponding three bits of each clause label, transports the leaves by their parents, and fixes the two separate components. Conversely, every isomorphism preserves the state vertices (degree at least 6) and the clause vertices (degree 3). The edges between states recover the variable pairs. An isomorphism permutes them and flips each pair by some bit, indexed at the target. The three labels adjacent to any source clause vertex have parity zero. Their images have parity equal to the sum of the three target flip bits. This must be the parity of the target clause, yielding a satisfying assignment.

Use a matrix $P$ with target vertices as rows and source vertices as columns. Entries between different groups are zero. On each pair of state vertices, entries are $\ell_{i,a+c}$ for source and target bits $a,c$, where addition is modulo 2. On leaves, the same pair rule applies separately to each variable and private-leaf index. Inside a clause group $e$, set $P_{c,a}=\prod_{i\in e}\ell_{i,a_i+c_i}$. Use the identity on the fixed components. Entries are zero, one or single monomials of degree at most 3.

The following all have polynomial sparse-size and constant-degree PC derivations from the PCR axioms.

\begin{enumerate}
\item \emph{Row and column sums.} For a state or leaf pair, the sum is a complement equation. For a fixed source or target clause label, summing over all eight possible flip triples gives $\prod_{i\in e}(\ell_{i,0}+\ell_{i,1})$, which equals 1 by telescoping the complement equations. The products excluded from the row or column are precisely the forbidden assignments, hence vanish by input axioms.
\item \emph{Orthogonality and idempotence.} In one row, distinct nonzero entries prescribe incompatible flips somewhere, and likewise in one column. Their pairwise products are multiples of $\ell_{i,0}\ell_{i,1}$. Each entry is idempotent by the Boolean axioms. Together with the sums this proves $PP^{\mathsf T}=P^{\mathsf T}P=I$.
\item \emph{Adjacency transport.} For adjacency matrices $A_0,A_b$, if $A_0(v,v')\ne A_b(u,u')$ then $P_{uv}P_{u'v'}$ is zero or divisible by a literal collision. A state-pair edge requires the opposite bit in the same pair. A leaf edge requires the same bit as its parent. A clause-to-state edge requires incidence and the same bit. Each change in adjacency within the allowed groups therefore requires two incompatible flips of a shared variable. All other adjacencies are fixed under the group rules. Now expand
   \begin{align*}
   (P A_0 P^{\mathsf T})_{u,u'}-A_b(u,u')
   &=\sum_{v,v'}(A_0(v,v')-A_b(u,u'))P_{uv}P_{u'v'}\\
   &\quad +A_b(u,u')\left((\textstyle\sum_v P_{uv})(\textstyle\sum_{v'}P_{u'v'})-1\right).
   \end{align*}
   The terms in the sum vanish by the collisions, and the last expression follows from the two row sums by telescoping. Thus $P A_0P^{\mathsf T}=A_b$.

\end{enumerate}
\paragraph{Tensor equations and sparse-size transfer.}

For a graph $G$ of this form, take the slices $E_{11},\ldots,E_{NN},A_G$ of size $N\times N$. Pad the first two modes with zeros to make a cube of side $N+1$. The span of the rank-one slices in the resulting slice space is the diagonal space $D$. Indeed, for a diagonal matrix $D_0$ and $\lambda\ne 0$, the matrix $D_0+\lambda A_G$ has a $2\times 2$ submatrix $\lambda I_2$, using one endpoint of each separate edge for rows and the opposite endpoints for columns. Inside $D$ the only rank-one lines are the individual $F E_{ii}$.

Consequently a tensor isomorphism induces a left-right equivalence of the slice spaces that preserves $D$ and permutes its rank-one lines. If $X E_{ii}Y^{\mathsf T}$ is a multiple of $E_{jj}$, then $Xe_i$ and $Ye_i$ are multiples of the same $e_j$. Thus on the first $N$ coordinates both matrices act monomially with the same permutation. They send $A_G$ to a matrix in $F A_H+D$ with nonzero coefficient of $A_H$ and zero diagonal. This sends the adjacency nonzero pattern to that of $A_H$, giving a graph isomorphism. Conversely a graph permutation acts on all three modes, preserving the last position. This also proves nonisomorphism after scalar extension.

For the formal projection, substitute $\operatorname{diag}(P,1)$ in each mode and its transpose in each inverse. The inverse and adjacency-slice equations follow from the preceding identities. Action equations for the diagonal slices reduce to
\[
\sum_v P_{uv}P_{u'v}P_{tv}-\boldsymbol{1}_{u=u'=t}.
\]
If the indices differ, column orthogonality annihilates each summand. When all are equal, idempotence and the row sum give the equation. The padding equations are identically satisfied. In a fixed finite field, each projected entry is idempotent so the added field equations also follow.

A substitution by degree-at-most-3 monomials cannot increase the number of terms in a proof line. Each multiplication inference can be simulated with at most three such inferences, and the simulations of all projected axioms together have polynomial size. Therefore size $S$ for a TI refutation would give a PCR refutation of size at most $3S+\operatorname{poly}(N)$, and degree $D$ would give degree at most $\max(3D,O(1))$. Since $N=\Theta(k)$, the source bounds give both claims. For a prescribed large $n$, choose $k=\Theta(n)$ with $N+1\le n$ and pad the tensors with zeros and the substitutions with identities. Zero padding preserves the essential spaces of a tensor in each mode and therefore preserves nonisomorphism.
\end{proof}

\section{Multiplicity spaces in linear actions}\label{sec:representations}
\subsection{Multiplicity spaces and the degree-two exception}

Consider finite-dimensional representations $A,B$ of a finite quiver over $F$. An arrow $\alpha:u\to v$ has matrices $A_\alpha,B_\alpha$. Use only
\[
 X_v A_\alpha=B_\alpha X_u,\qquad
 Y_vX_v=I_{A_v},\qquad X_vY_v=I_{B_v}.
\]
Let $H=\operatorname{Hom}_F(A,B)$ be the solution space of the first family. Over an algebraic closure write $a_T,b_T$ for multiplicities of each indecomposable type $T$.

\begin{theorem}\label{thm:quiverdegree}
If all multiplicities agree the representations are isomorphic over $F$. Otherwise the degree is zero if precisely one space at some vertex has dimension zero. In the remaining cases it is two exactly when, at some vertex $v$, there are endomorphisms $C,D$ of $A_v,B_v$ satisfying
\[
 X_v C=D X_v\quad(X\in H),\qquad \operatorname{tr}C\ne\operatorname{tr}D .
\]
For all other negative pairs the exact degree is
$\max\{3,\min_{a_T\ne b_T}\delta_F(a_T,b_T)\}$.
\end{theorem}

\begin{proof}
At a fixed degree cutoff the consequence space is obtained by iterating span and multiplication by variables on the intersection with the previous degree filtration step. These linear operations commute with extension of scalars. Constant vertex basis changes induce linear substitutions and linear recombinations of axioms, hence preserve the cutoff for bounds at least two. If an isomorphism exists over the closure, it is defined over a finite extension. Restricting scalars gives isomorphic equal positive numbers of copies of the two original objects. Krull--Schmidt cancellation gives the assertion over $F$.

We use the following fact about systems on disjoint variable sets. Their union has refutation degree the least of the individual degrees. For a cutoff $d$ below all those degrees choose in each local polynomial space through degree $d$ a basis adapted both to its degree filtration and to its degree-$d$ consequence space. At each degree first extend the selected basis of consequences at that level, then complete the full basis. Include one as a complementary vector at degree zero. Products of total degree at most $d$ form a filtered basis globally. The span of products with at least one selected consequence factor contains the usable axioms and misses one. Its intersection with degree at most $d-1$ has the identical description at the smaller total degree, still using the original local consequence spaces. Multiplication on this intersection preserves the span by local closure. This proves the fact.

Over the closure use the same based representative of each type on both sides. Specialize $X,Y$ independently by type to $P_T\otimes I_T,Q_T\otimes I_T$, setting off-type entries to zero and using identities on equal multiplicities. All arrow equations vanish and inverse equations become copies of the two-sided rectangles. This yields the lower bound by the disjoint-system fact.

For the upper bound derive the reverse equations in degree three by multiplying the forward equations on both sides by the corresponding inverse maps and using the inverse identities. Project the two formal tuples linearly onto their respective morphism spaces. Projection errors are scalar combinations of the linear morphism equations. Thus both inverse identities for the projections follow in degree three by telescoping. In the radical quotient of $\operatorname{End}(A\oplus B)$ the resulting opposite corners are inverse rectangles with sizes $a_T,b_T$. Indeed projections onto indecomposable summands have local endomorphism rings, hence are primitive, remaining so modulo the radical. Two such projections become equivalent exactly for isomorphic summands, since inverse maps modulo a nilpotent ideal lift to isomorphisms. The residue division rings are scalars over the closure. Artin--Wedderburn now gives one matrix algebra per type. Each quotient coordinate is linear on morphisms and extends linearly to all tuples, so the rectangular equations cost at most degree three. Substitution of linear forms in Theorem~\ref{thm:rectdegree} gives the upper bound.

Apart from a literal constant, the only usable degree-one lines are homogeneous. In degree two take the span of all inputs and all products of forward equations by variables. Unless this contains a nonzero constant, its degree-one part remains just the forward span, by homogeneous components. It is therefore closed under legal multiplications. A linear combination of inverse equations has quadratic part
$\sum_v\operatorname{tr}(Y_v(X_v C_v-D_vX_v))$
and constant part $\sum_v\operatorname{tr}(D_v-C_v)$. Cancellation against the products is possible exactly when each coefficient of $Y_v$ vanishes on $H$. Nonzero total trace discrepancy implies one at some vertex, and a single such vertex suffices.
\end{proof}

\begin{corollary}\label{cor:conjugacydegree}
For nonconjugate square matrices of the same positive size the system
$XA=BX,\ XY=YX=I$ has degree two exactly when the minimal polynomials differ or some eigenvalue has unequal algebraic multiplicities viewed in the coefficient field. Otherwise the degree is $\max\{3,\min_T\delta_F(a_T,b_T)\}$ over mismatched Jordan types (eigenvalue and exact block length).
\end{corollary}
\begin{proof}
Use the one-loop quiver. At a common eigenvalue use powers of the nilpotent part numbered from zero in each chain. Maps from length $l$ to length $m$ are spanned by shifts $u\mapsto u+t$ with $\max(0,m-l)\le t<m$, dropping out-of-range positions. Each can occur alone in its block pair. Comparing entries in the trace test forces equality of diagonal labels at linked positions. Conversely diagonal matrices constant on the links satisfy the test's intertwining requirement. In a block pair all linked positions are connected since the first source position reaches every linked target position and the last target position receives every linked source position. These components meet across pairs at the same eigenvalue. Isolated positions occur precisely when an eigenvalue is missing on one side or the two maximum chain lengths differ. Each isolated position gives a trace discrepancy by itself. Otherwise there is one component per eigenvalue, giving the stated multiplicity test.
\end{proof}

\begin{corollary}\label{cor:onearrow}
For one arrow $F^m\to F^n$ with unequal ranks $r=\operatorname{rank}A$, $s=\operatorname{rank}B$, write $u=\min(r,s)$ and $w=\max(r,s)$. The degree is two if $u=0$, $s=m$ or $r=n$. Otherwise it is
\[
 \max\{3,\min\{\delta_F(u,w),\delta_F(m-w,m-u),\delta_F(n-w,n-u)\}\}.
\]
\end{corollary}
\begin{proof}
The types are an identity arrow and the two vertex simples. In rank normal forms the source forward map has row blocks of sizes $s,m-s$ and column blocks $r,m-r$, with only its upper right block forced zero. At the target use $n$ in place of $m$ and force only the lower left block zero. The upper left blocks coincide, so each projection separately permits every remaining matrix unit. As in the preceding proof the trace test reduces to equality of diagonal labels on the permitted row-column edges. Both graphs are connected unless one of the stated exceptional conditions holds, in which case there is an isolated coordinate.
\end{proof}

\section{Congruence and the arithmetic obstruction}\label{sec:congdegree}

\subsection{Geometric degree for general bilinear forms}

Suppose $\operatorname{char}F\ne2$. For a matrix $A$ over the algebraic closure use the two-arrow representation $(A,A^{\mathsf T})$ from one vertex to the other. Duality exchanges vertices, exchanges arrows and transposes matrices. Group the indecomposables in duality orbits. For two different dual types count the multiplicity of either. For an isodual type with symmetric identification with its dual count its multiplicity. For an isodual type with skew identification count half its multiplicity. These are the multiplicities of whole congruence blocks, including singular ones, in the selfadjoint decomposition of Horn and Sergeichuk \cite[Sections~2--3]{HS}.

\begin{theorem}\label{thm:congruencedegree}
For square matrices of the same positive size use
$XAX^{\mathsf T}=B,\ XY=YX=I$. Equal congruence multiplicities over the closure preclude a refutation. Otherwise apply the following tests in order.
\begin{enumerate}
\item The degree is zero if $A=0$ or if $A$ is alternating and $B$ has a nonzero diagonal entry.
\item The degree is two if $A$ is symmetric and $B$ is not symmetric, or $A$ is alternating and $B$ is not alternating.
\item In all remaining cases the exact degree is
$\max\{3,\min_C\delta_F(a_C,b_C)\}$ over unequal congruence multiplicities.
\end{enumerate}
\end{theorem}

\begin{proof}
Degree zero is tested in the given coordinates, since combining quadratics to give a constant costs degree two. The tests for a constant entry follow by using independent rows of $X$ off the diagonal and a single row on it. Otherwise no degree-one multiplication can start at cutoff two unless a constant has already been obtained. Inverse equations have distinct quadratic bidegree from the congruence equations and yield no constant by themselves, as witnessed by $X=Y=I$. Hence degree two detects exactly whether $B$ lies outside the linear span of all $XAX^{\mathsf T}$ over the closure. For nonalternating $A$, substitutions $X=vu^{\mathsf T}$ with $u^{\mathsf T}Au\ne0$ span the symmetric matrices. For nonsymmetric $A$, using only two rows with nonzero skew pairing and subtracting the result with those rows exchanged spans the alternating matrices (one may first isolate the off-diagonal entries by subtracting the single-row terms). This proves the first two tests.

For higher degrees work over the closure. The vertex maps $f=(Y^{\mathsf T},X)$ intertwine the two-arrow representations in degree three, since
\[
 XA-BY^{\mathsf T}=(XAX^{\mathsf T}-B)Y^{\mathsf T}
                     -XA(YX-I)^{\mathsf T}.
\]
Use the transposed forms for the other arrow. The adjoint $f^\dagger=(X^{\mathsf T},Y)$ is inverse by the original inverse equations. Project $f$ linearly to the morphism space as in Theorem~\ref{thm:quiverdegree}, and use its adjoint in reverse. The two projected products are identities in degree three.

In the radical quotient the adjoint exchanges distinct dual factors. On an isodual type $U$, some identification $J:U\to U^*$ has $J^*=\epsilon J$ with $\epsilon=\pm1$. Indeed for any identification one of its symmetric or skew parts is invertible by locality of the endomorphism ring. The sign is unique since the residue endomorphisms are scalars and $2\ne0$. Relative to $J$ the self-duality gives a nonsingular multiplicity form with transpose equal to $\epsilon$ times itself, by taking the transpose of the scalar entries in the quotient. Hence it is symmetric or alternating respectively, and the alternating dimension is even. On multiplicity maps the adjoint is $P\mapsto H_A^{-1}P^{\mathsf T}H_B$ for these forms. The congruence decomposition quoted above realizes a pair of distinct duals, a symmetric single copy or an alternating pair as one whole block. Thus mismatches in the first two cases give ordinary inverse rectangles on the indicated counts. In the alternating case counts $a<b$ give rectangles on dimensions $2a,2b$ with symplectic adjoints. If $a=0$ the projected inconsistency is immediate.

For $a>0$ the trace or elementary-coefficient bound is unchanged by doubling, since the characteristic is not two. To obtain the sharper bound $a+2$, let $P$ be the $2b$ by $2a$ matrix in symplectic bases, choosing the opposite direction if necessary. From $P J_{2a}P^{\mathsf T}=J_{2b}$ with the standard paired alternating matrices, select the first row of each symplectic pair to obtain a $b$ by $2a$ matrix $T$ with pairwise orthogonal rows for $J_{2a}$. It has a right inverse given by the corresponding columns of the adjoint.

All $(a+1)$-minors of $T$ follow in degree $a+1$ from these zero pairings. Indeed wedge any $a+1$ rows into $W$. For each $j\ge1$ contract by the sum of coordinate covectors of degree $2j$ consisting of $j$ entire symplectic slots in interleaved order. On $2j$ rows this covector evaluates to the Pfaffian of their alternating Gram matrix, by expansion over pair partitions (equivalently the identity over the rationals by divided exterior powers, then over the integers by polynomial identity). Thus every coefficient of the contraction vanishes in degree $a+1$, by expanding each Pfaffian against the remaining wedge.

To recover a particular coefficient $W_S$, let $S$ use $d$ complete slots, so exactly $d-1$ slots are missing. Write $M$ for the latter set. For every $U\subseteq M$ retain the singleton coordinates of $S$ and the complete slots $U$ in the contraction for $j=d-|U|$. This sums the coefficients with those singletons and any $d$ complete slots containing $U$. Removing adjacent pairs incurs no sign change. Summing with weights $(-1)^{|U|}$ leaves precisely $W_S$ by inclusion-exclusion. Descending cofactors with the right inverse of $T$, starting at $k=a$ as in Theorem~\ref{thm:rectdegree}, now gives degree at most $a+2$. This proves the upper bound including the degree-three preparation.

Finally in congruence block coordinates specialize $X,Y$ on copies of each mismatched block $C$ to $P_C\otimes I$ and $P_C^{\mathsf T}\otimes I$ with $P_C$ of size $b_C$ by $a_C$. Use identities on matched types and zero cross terms. Congruence equations become entries of $(P_CP_C^{\mathsf T}-I)\otimes C$, and the inverse equations supply both transpose rectangles. Theorem~\ref{thm:rectdegree} and the disjoint-system argument give the lower bound. Congruence changes preserve cutoffs at least two by linear substitutions, as required.
\end{proof}

\subsection{Finite-field diagrams with large auxiliary spaces}

Over finite fields, nonisometry can survive after the underlying representations become isomorphic. We need a bound measuring the size of the multiplicity spaces rather than the total number of coordinates in the diagram.

\begin{theorem}\label{thm:arithdiagram}
Let $F=\mathbb F_q$ with $q$ odd. At vertices of a finite quiver allow any finite list of labelled bilinear forms on each space, including polarizations of quadratic forms. Use forward arrow equations, two-sided inverses, the equations $X_v^{\mathsf T}B_{vi}X_v=A_{vi}$ for corresponding forms, and field equations on all entries. Double the quiver by adjoining dual vertices, the transpose of every arrow in reverse direction between duals, and arrows from each vertex to its dual for each form and its transpose. Suppose every nonzero direct summand of either doubled representation is nonzero at some vertex of dimension at most $m$ in that representation, with $m\ge1$. Every negative instance has ordinary PC degree $O(qm)$. In particular this applies to arbitrary labelled matrix tuples under simultaneous congruence with $m$ the matrix side.
\end{theorem}
\begin{proof}
Write $A,B$ also for the doubled representations. Use the inverse transposes as forward maps on dual vertices. Each morphism equation follows in degree at most three by transposing or cancelling with an inverse. For an original arrow the reverse intertwining identity follows by multiplying the original equation on both sides by inverse maps. For a form the forward identity is $B_{vi}X_v=Y_v^{\mathsf T}A_{vi}$, obtained by left multiplication by $Y_v^{\mathsf T}$. The adjoint on morphisms transposes the maps at exchanged vertices, so the adjoint of the formal forward map is its formal reverse. Project onto the morphism space as before. Both adjoint product identities follow in degree three. Actual invertible morphisms with inverse their adjoint correspond precisely to isometries of the original diagrams, since dual maps are then forced to be inverse transposes.

Use the radical quotient of $\operatorname{End}(A\oplus B)$ over $F$ itself. For an indecomposable $U$ the residue division ring of its endomorphisms is a finite field $K$ of degree $e$ over $F$, by Wedderburn's little theorem. If its multiplicity on one side is $r>0$, then $re\le m$. Indeed choose a small vertex seeing one such summand. Its nonzero vertex space is a module over the local endomorphism algebra of $U$, with each composition factor of $F$-dimension $e$. All $r$ copies occur at that vertex. If multiplicities differ, Theorem~\ref{thm:rectdegree} applied to the projected inverse rectangles gives degree $O(m+1)$. Extension coefficients cause no problem by the scalar-extension argument above, with the same original field axioms.

Otherwise fix an isomorphism $\phi:A\to B$ of doubled representations. In $E=\operatorname{End}(A)$ let $*$ be the adjoint involution and set $h=\phi^\dagger\phi$. For the projected reverse map $R$ the linear readout $L=R\phi$ satisfies $L^*L=h$ in degree three. An actual solution gives the isometry $\phi L^{-1}$. Solvability modulo the radical $J$ suffices. Indeed $J$ is involution stable. For a unit lift $L_0$ of a quotient solution, $(L_0^{-1})^* h L_0^{-1}=1+j$ with $j$ selfadjoint and nilpotent. Its selfadjoint polynomial square root with constant coefficient one exists by recursively matching coefficients, dividing only by two. Multiply $L_0$ on the left by that root.

On two simple factors exchanged by $*$, one component of $L$ can be set equal to the identity and the other solved for, by selfadjointness of $h$. On a fixed factor $M_r(K)$, the involution is adjoint to a nonsingular symmetric, alternating or Hermitian form. Indeed, composing with transpose and the induced field automorphism gives an inner automorphism by Skolem--Noether. Squaring the involution shows that its defining matrix agrees up to a scalar with its conjugate transpose. With nontrivial field automorphism the scalar has norm one and may be normalized away by Hilbert 90. With trivial automorphism it is a sign. This is the finite-field algebra-with-involution approach to isometry, as in Ivanyos and Qiao \cite{IQ}.

Writing $H$ for the defining matrix, the question on this factor is equivalence of $H$ and $Hh$. Nonsingular alternating forms of a given size are equivalent by symplectic reduction, and likewise Hermitian forms by orthogonalization and surjectivity of finite-field norm. Symmetric forms are classified by dimension and determinant square class. Indeed diagonalize and normalize the entries to one or a fixed nonsquare. A pair of nonsquares can be removed since every element is a sum of two squares by counting, and $(x,y),(-y,x)$ have equal norms and are orthogonal.

Consequently on a negative instance some symmetric factor has $\det h$ nonsquare in $K$. Taking determinants of the norm equation gives $(\det L)^2=\det h$ on this factor in degree $O(r+1)$ by telescoping. Conjugate the coefficients under all $e$ field automorphisms over $F$ and multiply the resulting identities in degree $O(re+1)$. This gives $P^2=c$, where $P$ is the product of the conjugate determinant polynomials, of degree at most $re$ with coefficients in $F$. The scalar $c$ is nonsquare in $F$ since
$c^{(q-1)/2}=(\det h)^{(q^e-1)/2}=-1$.
Now $P^q=P$ follows from the coordinate field axioms in degree at most $qre$ by Frobenius and termwise replacement. But $P^q=c^{(q-1)/2}P=-P$, so $P=0$ and $c=0$, a contradiction. Since $re\le m$ this proves the bound.
\end{proof}

\section{Finding a small cover and lifting its quotient maps}\label{sec:cover}
Let $F$ be a finite field of odd order $q$. Write $n$ for the largest side of a trilinear form. A cover of cost $s$ consists of subspaces in its three argument spaces, of total codimension $s$, on whose product the form vanishes. Minimum cost equals slice rank over $F$, by expanding in adapted bases.

\begin{theorem}\label{thm:slice} Suppose one of two same-format input forms has slice rank at most $s$. The following conclusions hold against an arbitrary second input.

\begin{enumerate}
\item Isomorphism and a witnessing triple reduce deterministically to $q^{O((s+1)^6)}$ simultaneous matrix congruence instances of polynomial size. The overhead is $q^{O((s+1)^6)} n^{O(1)}$. No decomposition or distinguished subspaces are inputs. In particular there is a randomized fixed-parameter search algorithm for fixed odd $q$.
\item On negative instances ordinary Polynomial Calculus has refutation degree $O(q(n+(s+1)^4))$ on the cubic action and inverse matrix systems with field equations. Thus for fixed odd $q$ the linear degree bound holds even for slice rank growing as $O(n^{1/4})$.

\end{enumerate}
\end{theorem}

We use the trilinear form convention in this section. The identity
$T'(g_1x,g_2y,g_3z)=T(x,y,z)$ is the original action equation
in reverse with transposed maps. Applying the named inverses in
all three modes gives it with constant degree cost. Slice rank
permits unbounded flattening ranks in all three directions. Take
a direct sum of three full-rank square matrices tensored with
one-dimensional factors in three different positions.

\begin{proof}
Only quotient maps are enumerated. Their lifts, which may require linearly many field elements even at bounded slice rank, enter a simultaneous quadratic problem.

\paragraph{A cover respected by every isomorphism.}

Assume $1\le s\le 3n$, using $s=1$ also for zero forms. In one mode let $E_t$ span the vectors whose contraction matrix has rank at most $t$. In a cover of cost at most $s$ every vector of the cover space $K$ in this mode has contraction rank at most $s$, since the matrix vanishes on the other two cover spaces.

Construct a set $S$ meeting every affine space of codimension at most $s+1$. In dimension $b$, use the vectors
\[
 (\operatorname{Tr}_{L/F}(y x^j))_{0\le j<b},\qquad x,y\in L,
\]
where $L/F$ has the least positive extension degree giving size greater than $(b+1)q^{s+1}$. For any independent list of at most $s+1$ rows, the corresponding polynomials evaluated at some $x$ are linearly independent over $F$. Avoid the roots of all nonzero $F$-linear combinations. Nondegeneracy of trace now gives the claim by varying $y$. Enumeration and even construction by testing monic polynomials and trial division cost $q^{O(s+1)} n^{O(1)}$. Every affine coset of $K$ is affinely spanned by its intersection with $S$, since any proper affine hyperplane in it misses a parallel translate there.

Let $H_t$ span just the members of $S$ passing the rank test. Thus
\[
 K\subseteq H_s,\qquad H_t\subseteq E_t\subseteq H_{t+s}\quad(t\ge s).
\]
The last inclusion uses the whole coset through each passing vector, whose ranks are at most $t+s$. Use the same threshold on both inputs in this mode. Among $t=s,2s,\ldots,(2s+1)s$ find a step with $H_t=H_{t+s}$ on both inputs. If both have small covers, the two chains have at most $2s$ strict increases altogether. Failure therefore certifies a negative answer. At the chosen step use $H=H_t$. Even if just the first tensor has small slice rank, an isomorphism would imply small covers for both, hence must identify the chosen spaces since they then equal $E_t$. The choice of step may depend on the pair.

Restrict the form to the three spaces $H_i$. Replace each by its radical $R_i$ for this restriction, the kernel of its flattening. The restricted flattening in mode one has rank at most $s+2st_{\max}$, where $t_{\max}=(2s+1)s$. Indeed extend bases of $K_i$ to $H_i$ by at most $s$ passing vectors per mode. The first complementary vectors contribute at most $s$ to the image dimension. On $K_1$ the output vanishes on $K_2\times K_3$ and is determined by contractions against the complementary vectors of modes two and three. Each of these maps has rank at most $t_{\max}$. The other modes obey the same estimate. Thus $R_i$ form a cover, each of codimension at most $b_0=2s+2st_{\max}$. Reject incompatible dimensions or excessive codimensions. Every possible isomorphism preserves the chosen spaces.

\paragraph{Retaining the unknown lifts.}

Enumerate invertible maps on the quotients by $R_i$ and identify corresponding quotients $Q_i$ via one guess. Choose arbitrary splittings. The sought maps on $V_i=R_i\oplus Q_i$ have form
\[
 (r,a)\longmapsto (P_i r+U_i a,a)
\]
with $P_i$ invertible. Use primed spaces for the output. Introduce
\[
 W=F\oplus\bigoplus_i\big( R_i\oplus\operatorname{Hom}(Q_i,R_i)\big)
\]
with coordinates $(t,(r_i,D_i)_i)$. For every triple $a_i$ of basis vectors or zero of $Q_i$, put on $W$ the quadratic form
\[
 t^{-1}T\big((r_i+D_i a_i,t a_i)_{i=1}^3\big).
\]
This is polynomial division by a formal variable. The cover kills the constant term in $t$.

Use a diagram of spaces $F,W,V_i$, with projection $W\to F$, all arrows $W\to V_i$ given by $(r_i+D_i a,t a)$ for $a=0$ or a basis vector, and all quotient coordinate maps $V_i\to F$. Require commuting invertible maps of diagrams and preservation of the labelled quadratics on $W$. Also preserve the square on $F$. The scalar map is a sign, which we normalize to one by multiplying every map by this sign. Commutation forces the displayed triangular maps on $V_i$ and on $W$ forces
\[
 r_i'=P_i r_i,\qquad D_i'=P_i D_i+tU_i,\qquad t'=t.
\]
Now an isomorphism of tensors preserves the quadratics by substitution. Conversely put $t=1,D_i=0$ and let all $r_i$ vary. The tested vectors span each $V_i$ independently, giving the tensor identity.

For reduction to symmetric isometry take two copies of the primal diagram and one copy of its dual spaces. Pair each primal copy separately with the dual by labelled symmetric off-diagonal forms per vertex. Intersecting their radicals over vertices for one copy isolates the opposite primal copy. Within each primal copy the individual radicals then isolate the vertex summands by intersecting over all other vertices. The induced dual quotient forces equal primal maps on the two copies and inverse transposes on that quotient. Use additional symmetric off-diagonal arrow forms pairing $Ax_v$ with a dual vector at $w$ for each arrow $A:v\to w$, and quadratics on the first primal copy. Evaluating on one primal and one dual vector recovers commutation regardless of any shear of the dual. Conversely block diagonal maps suffice. Thus Ivanyos and Qiao \cite[Theorem~7]{IQ} supply randomized polynomial-time search. The enumeration costs at most $q^{3b_0^2}$ and the diagram is polynomial in $n$.

\paragraph{Degree bookkeeping for the intrinsic spaces.}

Use the exact spaces $E_s$ in each mode for the degree proof. Their codimensions are at most $s$ on the source, and the radical argument applies with $t_{\max}=s$ because the spaces are spanned by passing vectors. This saves two powers of $s$ in the enumeration cost measured in field coordinates.

These constraints cost only $O(qn)$ degree. Specialize the image of a fixed vector in a mode. For each possible image use the indicator product of $1-(\ell-c)^{q-1}$ on the corresponding linear coordinates $\ell$. Their sum is one and multiplication by the indicator kills each specialization equation modulo the field axioms. These identities follow by univariate division and $\ell^q=\ell$. A derivation under a specialization can therefore be multiplied throughout by its indicator at additive cost $O(qn)$, then summed. This applies also to deriving a common equation.

Under this specialization the two contraction matrices are related by invertible left and right maps. Unequal ranks give a degree $O(n)$ contradiction by taking a minor of order one greater than the smaller rank and expanding by Cauchy--Binet. The reverse identity uses the inverse equations. Substituting equal entries in a minor costs at most a constant times its order by telescoping products. Thus every passing source vector maps into the target span, by deriving the corresponding linear equations in all branches. Repeat with inverse maps, whose reverse cubic equations follow by contraction with the three inverses in constant degree. A dimension mismatch contradicts the resulting rectangular inverse equations by the same minors. These arguments are repeated separately, so degrees take a maximum. On the restricted spaces the cubic transport and inverse identities now hold by block substitution. Contracting a radical vector and cancelling the other two restricted invertible maps gives the linear equations for radical preservation in both directions. Again unequal dimensions are impossible.

Branch only on the induced forward quotient entries by the indicator method, at additive cost $O(q(s+1)^4)$. Singular guesses contradict invertibility by a constant kernel vector. For an invertible guess the inverse quotient maps are fixed too. In each branch the diagram maps and their inverses are affine linear in the original forward and reverse entries, by applying the formula of the preceding construction in each direction. All commutation, inverse and quadratic equations follow in constant additional degree. For the quadratics just compare coefficients after formal substitution into the cubic identities and shift the index of the power of $t$ down by one. The field equations for new entries follow by Frobenius linearity. It remains important to control degree by the original side, since $W$ may be much larger.

Apply Theorem~\ref{thm:arithdiagram} with $m=n$. Indeed the
outgoing maps from $W$ to the small vertices are jointly injective,
by evaluation at zero and the basis vectors together with projection
onto the scalar. The reverse transpose maps in the doubled diagram
have images spanning $W^*$. A summand projector zero on the small
vertices is consequently zero everywhere. This proves the hypothesis
even though $W$ can be much larger than $n$.
A solution of the diagram in a negative branch would give an
isomorphism, so there is an $O(qn)$-degree refutation there.
Affine substitution of the diagram variables preserves this bound,
since one can reuse the derived equations at their actual degrees.
Discharging the quotient guesses gives the asserted estimate.
\end{proof}

\section{Small supports and a typical source}\label{sec:source}

Instead of fixing an entire mode, one may fix the images of a short
tuple of slices. The remaining degree cost depends on how many
endomorphisms of the shorter tuple fail to extend to the full tuple.
We work directly with Nullstellensatz representations.

Let $A_1,\ldots,A_m$ and $B_1,\ldots,B_m$ be the matrix slices of
two tensors, in $F^{a\times b}$, where $F=\mathbb F_q$. Write
$\mathcal A,\mathcal B$ for their respective spans. After a constant
change of label basis, select the first $t$ source slices. Put
\[
 E_j=\{(U,V)\in M_a(F)\times M_b(F):
              U A_i=A_iV\text{ for }1\le i\le j\},
 \qquad d_t=\dim E_t-\dim E_m .
\]
Here $E_j$ is an algebra under componentwise composition.

\begin{theorem}\label{thm:pinning}
Suppose $\dim\mathcal A=\dim\mathcal B$. If the two tensors are
nonisomorphic over $F$, the system with field equations has
Nullstellensatz degree at most
\[
             (q-1)(mt+d_t)+2(a+b)+12
\]
for every $0\le t\le m$.
\end{theorem}

\begin{proof}
If a polynomial of degree $D$ vanishes on the finite grid, it has an
ideal representation from the field equations with every product of
degree at most $D$. Reduce exponents by $x^q=x$ and use univariate
interpolation in each variable. The same bound holds on a linear space
with its linear equations adjoined. Substitute a linear projection
onto that space, telescope the difference a factor at a time, and
apply the grid argument to the projected polynomial. Changing tensor
bases preserves degree bounds since the variable matrices undergo
invertible linear substitutions, the action and inverse equations
undergo constant linear combinations, and $\ell^q-\ell$ is the
corresponding linear combination of field equations for an $F$-linear
form $\ell$.

Use the equations
\[
 P A_i=B(w_i) Q,\qquad B(w)=\sum_j w_j B_j .
\]
For $(X\otimes Y\otimes Z)A=B$ take $P=X$,
$Q=\bar Y^{\mathsf T}$ and $(w_i)_j=\bar Z_{ij}$ with named inverses.
Multiply the slice equations by the inverse label matrix and then on
the right by the inverse transpose of $Y$. Telescoping the two
inverse identities gives ideal representations of degree at most
five. Temporarily treat the displayed equations as generators.

For each assignment to the $mt$ selected entries of the $w_i$,
adjoin the corresponding linear equations, called pins. They give
linear equations on $(P,Q)$ with solution space $H$, obtained by
replacing the first $t$ vectors $w_i$ by constants. We temporarily
also use these linear equations as generators since they follow in
degree two from the pins and the displayed equations.
Set $g=\det P\det Q$, and let $\bar g$ be the product of the
determinants of their named inverses. The identity $g\bar g=1$
has degree cost $2(a+b)$ from the inverse equations, by expanding
determinants of products and telescoping columns against the identity.

For each invertible pair $h$ in $H$, we have $H=hE_t$ by left
multiplication. The invertible points of the spaces $hE_m$ partition
the invertible points of $H$ into cosets $hE_m^\times$.
Indeed an element of $E_m$ with both components invertible has
its componentwise inverse in $E_m$. Choose one representative $h$
for each coset. Let $e_h$ indicate $hE_m$ inside
$H$, the product of $1-\ell^{q-1}$ for $d_t$ linear forms cutting
out this subspace in $H$. The polynomial
\[
                   g\bigl(1-\textstyle\sum_h e_h\bigr)
\]
vanishes on $H(F)$, since intersections of distinct subspaces consist
of singular pairs. This includes the case of an empty sum. Use the
grid argument, multiply by $\bar g$, and cancel $g\bar g$. We obtain
$1-\sum_h e_h$ in degree at most $2(a+b)+(q-1)d_t$.

Write $h=(P_0,Q_0)$. For some $i$ the matrix
$C=P_0 A_i Q_0^{-1}$ lies outside $\mathcal B$. Otherwise the
two slice spaces would be equivalent by equality of dimensions.
Two surjections from $F^m$ onto the same space differ by an invertible
change of domain basis, by lifting a basis and completing it in the
kernels. Thus equivalence would give a tensor isomorphism even for
dependent lists. Now $e_h(PA_i-CQ)$ vanishes on $H(F)$, giving
a representation of degree at most $(q-1)d_t+1$. Subtract the
weighted action equation and cancel $Q$ on the right by its named
inverse. Applying a linear functional zero on $\mathcal B$ and one
on $C$ gives $e_h$ in degree at most $(q-1)d_t+3$. Sum to get
a contradiction.

Replacing the linear equations of $H$ by their representations adds
at most one degree. To discharge the pins multiply the resulting
identity by the product of $1-(x-c)^{q-1}$ over the assignments
$x=c$ in that branch. Each weighted pin is a multiple of its field
equation, and the indicators sum identically to one. This costs
$(q-1)mt$ degrees. Finally replace the slice equations by their
degree-five representations. The stated bound absorbs these costs.
\end{proof}

\subsection{Compression to flattening supports}

\begin{theorem}\label{thm:flat}
Suppose every flattening of both tensors has rank at most $r\ge1$.
Over $\mathbb F_q$ every negative pair with field equations has
Nullstellensatz degree at most
\[
                     (q-1)r^2+4r+24 .
\]
Over any field, geometric nonisomorphism gives a Nullstellensatz
refutation without field equations of degree $2^{O(r^2)}$.
Both assertions hold under a bound $r$ on tensor rank or on border rank.
\end{theorem}

\begin{proof}
In each mode place the image of the flattening first in the coordinate
basis. The two tensors are now supported on boxes of side lengths
$d_i$ and $d'_i$ respectively, each concise within its box. We
justify compression at the level of ideal representations, following
\cite[Theorem~4.1]{GGPS}.

For $j>d'_1$, the $j$th output slice in the first mode is zero.
Multiplying its action equations on the left by $\bar Y$ and on the right
by $\bar Z^{\mathsf T}$ yields
$\sum_{i\le d_1} X_{ji} A_i=0$ in degree five, where $A_i$ here
are the first-mode source slices. Their independence gives
$X_{ji}=0$ for $i\le d_1$. The reverse cubic equations have representations
of degree six by applying the three named inverses and expanding their
products against the identity one factor at a time. Thus the reverse
vanishing block of $\bar X$ has degree cost at most eight. The same
argument works in the other modes. Restricting each inverse identity
to the leading square block gives mutual inverse identities for
the $d'_i$ by $d_i$ forward blocks and the reverse blocks in degree
at most nine, since each omitted term contains a vanishing entry.

If the sizes differ, the larger identity factors through the smaller
space. Its determinant is one, whereas the determinant of the product
is identically zero by Cauchy--Binet. Telescoping the columns gives
degree at most $2r+9$ including replacement of the block equations.
Otherwise the original cubic equations on the box and these block
inverse equations describe the compressed problem exactly. An
isomorphism on the boxes extends by identity blocks.

Over the finite field take $m$ to be the smallest box side and $a,b$
the others. Both label flattenings have rank $m$. In
Theorem~\ref{thm:pinning} use $t=m$ and $d_t=0$, then replace the
block inverse equations by their degree-nine representations. This
proves the first estimate. For the geometric assertion there are at
most $6r^2$ variables and all equations have degree at most three.
The effective Nullstellensatz of Koll\'ar \cite{Kollar} gives
the stated singly exponential bound. One may replace each quadratic
$f$ by $xf,(1-x)f$ with an existing variable $x$ to use the all-cubic
bound, recovering multiples of $f$ at the same degree.
A certificate over the algebraic closure descends by consistency of its
linear coefficient system. Finally the flattening minors of order
$r+1$ vanish on sums of $r$ simple tensors and hence on their Zariski
closure.
\end{proof}

The same compression decides isomorphism at fixed border rank over a
fixed finite field by enumerating the three invertible box maps. For
rational inputs and equivalence over $\overline{\mathbb Q}$, testing
the geometric certificate bound by linear algebra involves a bounded
number of unknown coefficients at fixed $r$, so also takes polynomial
bit time. These tests never require a border decomposition.

\subsection{A uniform guarantee against all targets}

\begin{theorem}\label{thm:typical}
A deterministic polynomial-time test on the source alone accepts a
uniform $n\times n\times n$ tensor over $\mathbb F_q$ with probability
at least $1-q^{-2n\lfloor n/2\rfloor}$. For every accepted source,
every nonisomorphic target admits a Nullstellensatz refutation with
field equations of degree $O(qn)$.
\end{theorem}

\begin{proof}
For unequal label flattening ranks use the vanishing blocks and
determinants in the preceding proof with $r=n$. Otherwise we will
apply Theorem~\ref{thm:pinning} with two selected slices. The use of
small tuples for average-case isomorphism has precedents in
\cite{GQT}.
Here we need a tail estimate on the dimension of their endomorphism
algebra.

For two independent uniform slices put $h=\dim E_2$. For fixed
$P,Q\in M_n(F)$ define $u(P,Q)=\dim\{M:PM=MQ\}$ and $c(P)=u(P,P)$.
Counting pairs gives
\[
 \mathbb E q^h=\sum_{P,Q} q^{-2(n^2-u(P,Q))}.
\]
For each monic irreducible $f$ and positive integer $j$, let $v_{f,j}(P)$
count the $f$-primary blocks of length at least $j$ in the
$F[x]$-module of $P$. The Hom dimension between cyclic primary blocks
of lengths $i,j$ for the same $f$ is $\deg(f)\min(i,j)$, by choosing
the image of a cyclic generator. Distinct primaries give zero. Hence
$u(P,Q)=\sum_{f,j}\deg(f)v_{f,j}(P)v_{f,j}(Q)$ and
$2u(P,Q)\le c(P)+c(Q)$.

There are at most $2^n q^n$ similarity types by choosing a composition
of $n$ for the degrees of the monic invariant factors and then choosing
their coefficients. The conjugacy class of $P$ has size at most
$q^{n^2-c(P)+n}$. Indeed the determinant on its linear centralizer
is nonzero at the identity and has degree at most $n$. In the reduced
polynomial with individual degrees less than $q$, choose a monomial
of highest total degree. Its coefficient survives every specialization
of variables outside its support, by maximality of degree. Each
such specialization therefore has at least one nonzero evaluation.
This counts at least $q^{c(P)-n}$ units and proves the class bound.
Grouping the sum by similarity types yields
\[
              \mathbb E q^h\le (2^n q^n)^2 q^{2n}\le q^{6n}.
\]
Thus $\Pr(h>8n)\le q^{-2n}$. Test disjoint consecutive pairs among
the $n$ slices by linear algebra. The tests are independent, and
one passing pair gives $d_2\le8n$, as required. For $n=1$ the
probability assertion is vacuous.
\end{proof}

\section{Low matrix ranks in a complete family}\label{sec:low}

The rank of a matrix obtained by contracting one label is different
from the slice rank of the tensor. Here both quantities can be
computed exactly. We call a tensor concise if its three flattenings
have full rank. For each choice of label mode, write its slices as
maps $M$ between the other two spaces, dualizing as necessary.
The fixed-label endomorphism algebra consists of pairs $(g,h)$
satisfying $hM=Mg$ for every slice. The condition that all such pairs
are common scalars survives independent basis changes.

\begin{theorem}\label{thm:low}
Fix a finite field and an integer $k\ge1$. Three-tensor isomorphism remains
TI-complete under deterministic
polynomial-time many-one reductions even on the following recognizable
family. For an integer $b\ge2$ the matrix sides are
$n=b^k+3b$ and the label dimension is $O(n^{1+1/k})$. The tensors
are concise. Over every extension field the maximum rank of a
contraction in the designated label mode and the tensor slice rank
are both exactly $2b$, and the fixed-label endomorphism algebra is
scalar in each of the three modes.

For odd field order and $k\ge3$, negative pairs in this family have
ordinary Polynomial Calculus degree $O_q(N)$ with field equations, where $N$ denotes the largest side.
\end{theorem}

\begin{proof}
Let $S$ be a nonzero space of alternating bilinear forms on a
$b$-dimensional space $B$. Put $a=b^k+2b$, let $\dim A=a$, and
on $V=A\oplus B$ use as slices a basis of
\[
 \mathcal P(S)=
 \left\{\begin{pmatrix}0&C\\-C^{\mathsf T}&D\end{pmatrix}:
              C\in F^{a\times b},\ D\in S\right\}.
\]
The family includes all independent basis changes. The label count
is $ab+\dim S$. The elementary cross forms have zero common kernel
and images spanning the dual. This proves conciseness. Every matrix
has rank at most $2b$, with equality for a full column rank $C$.

Since the matrices vanish on $A\times A$, expanding in bases gives
slice rank at most $2b$. For the converse take two disjoint coordinate
$b$-spaces $A_1,A_2$ in $A$. Restrict the two arguments to $A_1\oplus B$
and $B\oplus A_2$ and the labels to the $2b$ matching cross forms
from $A_1$ to $B$ and from $A_2$ to $B$. Up to signs the result is
the diagonal tensor on $2b$ coordinates. For the diagonal on $l$
coordinates, a slice decomposition of cost $c_1+c_2+c_3$ gives
a vanishing product of subspaces of respective codimensions at most
$c_i$ by killing each one-variable factor. In the first subspace
choose a vector with at least $l-c_1$ nonzero coordinates by prescribing
ones at pivot positions. Its contraction has rank at least $l-c_1$
and at most $c_2+c_3$ by vanishing on the other two subspaces.
Restriction cannot increase slice rank, proving equality.

For each elementary cross form $E_{ij}-E_{ji}$, $h$ preserves
its image plane. Intersecting over two distinct neighbors of a
coordinate gives its line. Thus $h$ is diagonal and by transposition
so is $g$. The entries of $h$ on $A$ equal those of $g$ on $B$,
and conversely. A nonzero entry in a bottom form equates the two
scalars. With one physical argument as label, the matrices now act
by evaluation $M\mapsto Mv$. An endomorphism pair satisfies
$(fM)v=hMv$ for every $v$. As $hM$ is alternating,
$hM=Mh^{\mathsf T}$, so the preceding argument forces $h$ and $f$
to be common scalars. The two physical arguments are interchangeable.
All these proofs work also in characteristic two.

An isomorphism between two displayed tensors yields
$\mathcal P(S')=H\mathcal P(S)K^{\mathsf T}$. Alternation implies
$K^{-1}HM=MH^{\mathsf T}K^{-\mathsf T}$, hence $H=\lambda K$
by the scalar property. Thus the spaces are congruent. Conversely
congruence induces an isomorphism by a change of label basis.

For $v=(x,y)$ and $w=(x',y')$ all cross forms vanish on $(v,w)$
precisely if $x\otimes y'=x'\otimes y$. If both components of
$v$ are nonzero, $w$ must be a multiple of $v$. If $v$ lies in
just one summand and is nonzero, $w$ lies there too. Thus every
common totally isotropic subspace of dimension at least two is
contained in $A$ or $B$. Since $a>b$, $A$ is the unique largest one.
The forms annihilating $A$ in one slot recover $S$ on $V/A$.
Congruence therefore descends to congruence of $S,S'$, which
conversely extends by the identity on $A$.

Use the reduction from tensor isomorphism to alternating matrix
space isometry of
Grochow and Qiao \cite[Theorem~2.1]{GQ}. Take a basis of the output space and apply the construction
above. Incompatible dimensions and zero spaces can be handled directly.
For fixed negative instances take one-dimensional spaces on four
coordinates generated by forms of ranks two and four respectively.
All dimensions grow polynomially at fixed $k$.

We detail recognition to remove any requirement that the input supply
the decomposition. Check the format and label independence. For raw
slices $M_i$ solve the linear equations making $D M_i$ alternating,
including zero diagonal. In displayed coordinates their solutions
are scalar by the first endomorphism calculation. Under a change
$M_i\mapsto H M_i K^{\mathsf T}$ the line is spanned by $KH^{-1}$.
Require one solution line with invertible generator and use it to pass
to an alternating space $\mathcal M$.

Work over an extension of cardinality greater than $n$ and at most
$q(n+1)$, obtainable in polynomial time by testing monic polynomials
of logarithmic degree by trial division. Starting with $M=0$, if its
radical is not totally isotropic for $\mathcal M$, choose two radical
basis vectors paired nontrivially by some basis form $N$. On a complement
of the radical together with these two vectors, the determinant of
$M+tN$ has nonzero quadratic coefficient. It is the determinant on the
complement for $M$ times that on the two vectors for $N$, since the
two radical rows already require two factors of $t$ and a cross term
requires a third. The complement is nondegenerate for $M$ by passage
to the quotient. The polynomial has degree at most $n$, so scanning
the field increases rank by at least two. Repeat until the radical
is common totally isotropic.

On a member of the family this radical has dimension at least
$a-b>b$ and is contained in $A$ over the extension. Its common
perpendicular for all the forms is exactly $A$ by the cross forms.
Compute that perpendicular by linear algebra and require its reduced
echelon basis to be defined over the ground field, as it must be for
a transported $A$. Check the dimension and common isotropy. In any
complement write the cross and bottom blocks as $C_i,D_i$. Require
the cross projection to be onto and the space $S$ of bottom blocks
in its kernel to be nonzero. Changing the complement by a graph
$R:B\to A$ replaces the bottom blocks by
$D_i+R^{\mathsf T}C_i-C_i^{\mathsf T}R$. Solve the linear conditions
that they all belong to $S$. The original complement gives a solution
on members, and every solution gives containment in the displayed
template, hence equality by dimension. This proves recognition.

Finally the label dimension is at least $ab\ge b^{k+1}$. Thus
$(2b+1)^4=O(N)$ when $k\ge3$, and Theorem~\ref{thm:slice}
gives the claimed degree bound. The reduction enlarges the dimensions,
so this does not supply a linear bound in the original input side.
\end{proof}

\section{What remains open}

The single-slice examples distinguish three resources. The decision
algorithm needs only the ranks. The degree calculation needs the
rank gap and the available complementary dimensions. The size proof
depends on the survival of individual monomials under restriction,
a property that an arbitrary linear change of coordinates need not
preserve.

For the explicit diagonal examples in positive characteristic the
logarithm of the minimum sparse size lies between $\Omega(n)$ and
$O(n\log n)$. Is the factor $\log n$ necessary? Even in the single-slice
case it would be useful to know how much a choice of bases can change
the answer. A second question is whether the exact degree with binary
field equations can be determined for all rank gaps.

For fixed odd $q$, the degree bound for a source of slice rank $s$
is linear when $s=O(n^{1/4})$. The fourth power comes from fixing
maps between quotients of dimension $O(s^2)$. Can one handle those
maps without assigning every entry? In the different regime of
bounded ordinary or border rank, the gap over a fixed finite field
with field equations is between linear and quadratic degree in the
rank. These questions concern the degrees of refutations, even when
decision algorithms are already available.

\clearpage
\appendix
\section{Changing the graph encoding}\label{sec:graphs}

The graph in Section~\ref{sec:parity} serves two purposes. Its
isomorphisms transport the constraints, and its matrix entries
keep monomials sparse. We now ask which parts of the proof are
independent of this choice of encoding. The comparison here is
about degree. We do not transfer sparse size by dense substitutions.

Use simple graphs $G,H$ of equal order and edge count, without
isolated vertices and with at least one edge. The graph system has
variables $p_{ui}$ with target index first. Impose row and column
sums one, idempotence, collisions (distinct entries of any row or
column have product zero), and $p_{ui}p_{vj}=0$ when the adjacency
statuses of $ij$ and $uv$ differ. These equations include all local
constraints needed below. By a bounded-degree simulation we mean a
substitution of bounded degree for all variables of one system,
including inverse variables, with bounded-degree PC derivations of
all substituted axioms from the other. Bounds are absolute with
respect to graph size. Such a simulation carries degree $d$
to $O(d+1)$ by expansion of each multiplication. All systems in
this appendix use ordinary PC without field equations.

\begin{theorem}\label{thm:graphpaths}
In characteristic zero the graph system admits bounded-degree
simulations in both directions with each of the following four
encodings, including their conversion to ordinary three-tensors by
the block construction specified below.
\begin{enumerate}
\item The diagonal Lie representation from the tripled incidence code.
\item The edge representation of a direct sum of copies of
$\mathfrak{sl}_2$.
\item The subspace of the exterior square spanned by edges.
\item The radical-square-zero algebra of the bidirected graph.
\end{enumerate}
Thus the four ordinary tensor systems have pairwise comparable
PC degree on the same graph pair. For graphs containing at least
two isolated edge components, the diagonal and adjacency tensor
of Section~\ref{sec:parity} itself has a two-way comparison with
the graph system over every field.
\end{theorem}

The constructions draw on the incidence and Lie representations
of \cite{Lie}, the alternating space in \cite{HQ}, the graph
algebra of Grigoriev as described in \cite[Theorem~9.6]{GQI},
and the block construction of \cite{FGS}. We specify the maps
since equivalence of the underlying decision problems alone does
not imply the statement. Other graph-to-algebra encodings and
arbitrary choices of padding are outside this comparison.

\subsection{Rules for reading the substitutions}

We use two elementary calculations. First, for unordered edges
$ij,uv$ in increasing order the matrix
\[
 S_{uv,ij}=p_{ui}p_{vj}+p_{vi}p_{uj}
\]
obeys the permutation equations. In a column sum extend the sum
to all ordered target pairs, using collisions and adjacency
mismatches to discard the extra terms. This gives one by the
two column sums. Transposition gives row sums. Distinct entries
in a row or column prescribe conflicting images or preimages,
and the two orientations of one edge conflict as well. This
proves collisions and idempotence. With edges as rows in the
incidence matrix $D$, we have
$P D_G^{\mathsf T}=D_H^{\mathsf T}S$ by the same expansion,
holding one target endpoint fixed.

Second, an isomorphism of coordinatewise algebras with matrix
$Q=(q_{ui})$ and inverse $W=(w_{iu})$ yields the permutation
equations. Unit and multiplication give row sums, idempotence and
row collisions for both matrices. Multiply the $uv$ entry of
$QW=I$ by $q_{ui}$ and the $ij$ entry of $WQ=I$ by $w_{iu}$.
Then
\[
 q_{ui}w_{iv}=\delta_{uv}q_{ui},\qquad
 w_{iu}q_{uj}=\delta_{ij}w_{iu}.
\]
Taking $v=u,j=i$ gives $W=Q^{\mathsf T}$. This argument does
not require square variable matrices.

All statements that a variable matrix belongs to a fixed linear
space mean its defining linear equations have been derived.
A linear identity on the space can be substituted by taking
constant linear combinations of these equations. For a bilinear
identity on two such spaces, project the two arguments linearly
onto their spaces and telescope the two errors. The projected
identity holds coefficientwise by testing fixed basis vectors.
We will also use this procedure for a bounded number of factors.
It accounts for the PC steps when passing to quotients or
using identities on fixed spaces. No rule taking a radical of
a polynomial ideal is used.

\subsection{The diagonal and adjacency tensor}

Assume there are two isolated edge components, and use the tensor
with slices $E_{ii},A_G$ and its one zero padding coordinate on
the matrix sides. The forward substitution sends each mode to
$\operatorname{diag}(P,1)$ with transpose inverse. The graph
equations give $P A_G P^{\mathsf T}=A_H$ by expanding the two
row sums and discarding mismatched pairs. The diagonal calculation
is the one in Section~\ref{sec:parity}.

Conversely, use the inverse label map to express
$X E_{ii}Y^{\mathsf T}=D_i+\lambda_i A_H$ with $D_i$ diagonal
and all matrices padded. We claim $\lambda_i=0$ in bounded
degree. The two isolated edges give the minor $\lambda_i^2=0$.
For any vertex $u$, choose an isolated edge $vw$ disjoint from
$u$. The minor with rows $u,v$ and columns $u,w$ gives
$(D_i)_{uu}\lambda_i=0$. All these minors vanish by expanding
the outer product, so $\lambda_i X E_{ii}Y^{\mathsf T}=0$.
Multiplying by the two inverses gives $\lambda_i=0$.
This last cancellation avoids an invalid square-root inference.

In particular $X_{ui}Y_{vi}=0$ for $u\ne v$ and the padding
entries in column $i$ of both maps vanish by inverse contraction.
Put $p_{ui}=X_{ui}\bar X_{iu}$. Multiplying
$\sum_v\bar Y_{iv}Y_{vi}=1$ by $X_{ui}$ and using the off-diagonal
zeros shows $X_{ui}=X_{ui}\bar Y_{iu}Y_{ui}$. Interchanging the
two maps gives $p_{ui}=Y_{ui}\bar Y_{iu}$. These equations yield
idempotence, column sums and column collisions. Apply the same
argument to the reverse tensor equations, obtained by multiplying
by the inverse maps. The extracted matrix is the transpose, giving
row sums and collisions. Finally $X A_G Y^{\mathsf T}$ belongs
to the target slice space. At a distinct nonedge $uv$ its entry
is zero. Multiply by $p_{ui}p_{vj}$. Row collisions and
$p_{ui}X_{ui}=X_{ui}$, $p_{vj}Y_{vj}=Y_{vj}$ leave
$X_{ui}Y_{vj}A_G(i,j)=0$. Multiplication by the corresponding
inverse entries gives the mismatch equation. Use the reverse
calculation for the opposite mismatch. This completes the claim
over arbitrary fields.

\subsection{The two Lie representations}

For a representation $\rho$ use the equations
$X\rho_G(a)X^{-1}=\rho_H(Za)$ on a basis, with two-sided
inverses named throughout. In these equations the inverse notation
always stands for a variable matrix. Both directions of transport
are available by substituting $Z^{-1}$ and multiplying by inverses.

\paragraph{Weights.}
For $m$ edges put $M_G=[I_m\ I_m\ I_m\ D_G]$ and
$\rho_G(a)=\operatorname{diag}(M_G^{\mathsf T}a)$.
The forward substitution takes $Z=S$ and
$X=\operatorname{diag}(S,S,S,P)$. The incidence identity and
collisions give the equation column by column.

Conversely, let $E_c$ project onto the coordinates bearing one
distinct column $c$ of $M_G$. These projectors span the unital
algebra generated by the diagonal representation. Indeed a product
of coordinate functions and their complements selects any prescribed
binary weight. For a product of arbitrary length, process one
factor at a time. Its partial product $B$ is constant and its
conjugate is always written as $XBX^{-1}$, of degree two.
From membership of the conjugates of $B,C$ in the target weight
algebra derive membership for $BC$ by inserting $X^{-1}X$.
This keeps degree bounded even for a long product.
The reverse map gives an inverse algebra isomorphism.

Write $X E_c X^{-1}=\sum_d q_{dc} E'_d$. The second calculation
above gives a permutation matrix on distinct weights in PC.
Taking traces kills entries between weights of unequal multiplicity
in characteristic zero. Conjugating $\rho_G(a)E_c=(c^{\mathsf T}a)E_c$
gives
\[
 q_{dc}(d^{\mathsf T}Z-c^{\mathsf T})=0.
\]
The private weights $e_i$ have multiplicity three plus the
number of leaves on edge $i$. All other weights occur once since
two vertices share at most one incident edge. Thus the private
block gives an edge permutation matrix $S$, and summing the last
identity over private $c$ for $d=e_f$ gives $Z_{fi}=S_{fi}$.
Use $q$ itself on vertices of degree at least two. Assign leaves
in a fixed order on each edge, using $S_{fi}$ on matching slots
of edges $i,f$ and zero otherwise. Multiplicity matching guarantees
equal slot counts on every permitted pair. We obtain the vertex
permutation equations. For a matched vertex pair and matched edge
pair, the last display multiplied by the edge indicator gives
equality of the two incidence bits on that product of indicators.
The same statement for leaves follows from their slots. For a source
edge mapped to a nonedge multiply by the two vertex indicators
and sum over its possible target edges. Every term vanishes by a
wrong incidence bit, and the edge column sum gives the mismatch.
Reverse for the other direction.

\paragraph{Simple summands.}
Let $L=\bigoplus_i\mathfrak{sl}_2(F)$ act on
$\bigoplus_{ij\in E(G)}\mathfrak{sl}_2(F)\otimes\mathfrak{sl}_2(F)$
by the adjoint actions of the endpoints on their respective factors.
The action is faithful since there are no isolated vertices and on
an edge the two trace-zero actions on separate factors intersect
only in zero. In the forward direction take $Z=P\otimes I_3$ and
use the block $p_{ui}p_{vj}I_9+p_{vi}p_{uj}\tau$ from $ij$ to
$uv$, where $\tau$ flips the factors. Transposes are inverses by
the edge calculation. Multiplying by either orientation indicator
retains exactly the assigned endpoint action by collisions, and the
flip interchanges the two actions.

Conversely comparing commutators and applying a fixed linear left
inverse of $\rho_H$ gives $[Za,Zb]=Z[a,b]$. The centralizer of
the adjoint action on $L$ is spanned by the summand projectors $E_i$.
The off-diagonal blocks vanish by perfectness. On one summand,
commuting with $\operatorname{ad}(h)$ forces diagonality in the
standard basis of weights $0,2,-2$, and commuting with
$\operatorname{ad}(e)$ identifies the diagonal entries.
Conjugation by $Z$ transports this algebra by the bracket identity,
expanding target arguments by $Z^{-1}$. Thus
$ZE_i Z^{-1}=\sum_u p_{ui}E'_u$ yields the vertex equations.

For a source nonedge $ij$ with $i\ne j$, products $\rho_G(a)\rho_G(b)$ with
$a\in L_i,b\in L_j$ vanish. Transport these equations and multiply
by $p_{ui}p_{vj}$. To select arbitrary target arguments in $L'_u,L'_v$
use $E_iZ^{-1}a'$ and $E_jZ^{-1}b'$ as source arguments and
apply the projector identities. This gives
$p_{ui}p_{vj}\rho_H(a')\rho_H(b')=0$. If $uv$ is an edge, the
two standard diagonal elements have product with entry four on
its edge space. The reverse argument supplies the other mismatches.

\subsection{Edges in the exterior square}

Let $C_G$ have columns $e_i\wedge e_j$ for $i<j$ on edges.
Use $(\bigwedge^2 X) C_G=C_H Z$ with witnessed inverses.
In the forward direction use $X=P$ and for $Z$ subtract instead
of adding the two orientations in $S$. Their coefficients are
orthogonal idempotents, so the transpose remains an inverse.
The wedge equation follows by expansion.

For the reverse direction consider the space $L_G$ of matrices
$M$ for which $D(M)$ preserves the edge span, where
\[
 D(M)(x\wedge y)=Mx\wedge y+x\wedge My.
\]
Write $\delta_G(M)$ for the restriction in the edge basis.
Conjugation by $X$ carries $L_G$ onto $L_H$ and
$Z\delta_G(M)Z^{-1}=\delta_H(XMX^{-1})$. Indeed
$D(XMX^{-1})\bigwedge^2 X=(\bigwedge^2 X)D(M)$ by expanding
the two terms and cancelling the inverse, and the wedge equation
and its reverse give the assertions.

Entry $uv$ in $M$ is free precisely if
$N(v)\subseteq N(u)\cup\{u\}$, where $N$ denotes neighbourhood.
For $u\ne v$ this follows by applying $D(M)$ to each edge containing
$v$ and reading the coefficient after replacing $v$ by $u$.
The allowed units form a preorder. Indeed if $u$ dominates $v$
and $v$ dominates $w$, for distinct vertices any neighbour of $w$
other than $u,v$ passes through both inclusions. If $v$ itself
neighbours $w$, then $u$ neighbours $w$ by the first inclusion,
and $v$ neighbours $u$ by the second. Thus $L_G$ is an associative
block triangular algebra after ordering the mutual domination
classes. Its diagonal blocks are full matrix algebras. The radical
is the strictly off-block part since that ideal is nilpotent with
semisimple quotient. Each class induces a clique or an independent
set and two different classes are completely joined or disjoint,
by equality of neighbourhoods outside each pair.

Under the pairing $\operatorname{tr}(MN)$ on $L_G$ the kernel
is exactly the radical by the full diagonal blocks. Hence conjugation
preserves the radical by trace cyclicity, testing against a target
basis via the inverse. On the centres of the quotients it therefore
gives a permutation matrix $Q$ on classes by the coordinate-algebra
calculation. Explicitly, for the class projector $E_C$,
\[
 X E_C X^{-1}=\sum_B q_{BC}E'_B\pmod{\operatorname{rad} L_H}.
\]
Taking traces and multiplying by $q_{BC}$ shows that unequal class
sizes give zero entries. All steps use only fixed linear equations
for the radicals and for centrality modulo them, the latter tested
by commutators against basis elements.

Give an edge the sum of the positions of its endpoint classes
in a linear order with every strict domination moving upwards.
Each allowed unit acts on edges by weakly increasing that sum
whenever its image is nonzero. Radical units strictly increase it.
Hence a trace of a product of induced actions is zero if one
factor is radical. For distinct classes $C,D$ the number of
edges between them equals
$\operatorname{tr}(\delta_G(E_C)\delta_G(E_D))$.
Twice the internal edge count of $C$ equals
$\operatorname{tr}(\delta_G(E_C)^2-\delta_G(E_C))$.
These identities follow by counting endpoints on each diagonal
entry. Apply trace invariance under $Z$, substitute the last
display and multiply by $q_{BC}q_{B'D}$ or $q_{BC}$ respectively.
Collisions give equality of the corresponding counts on each
such product. Unequal counts annihilate the product in characteristic
zero. Choose fixed slots in each class and set $p_{ui}=q_{BC}$
for equal slots in equal-sized classes $i\in C,u\in B$, zero
otherwise. The class equations give the permutation axioms,
and the count identities give every adjacency mismatch because
all relevant adjacencies are constant between or within classes.

\subsection{An associative algebra}

Take the basis $e_i$ for vertices and $r_{ij}$ for both orientations
of each edge, with
\[
 e_ie_j=\delta_{ij}e_i,\quad e_kr_{ij}=\delta_{ki}r_{ij},\quad
 r_{ij}e_k=\delta_{jk}r_{ij},\quad r_{ij}r_{ab}=0.
\]
This is the square-zero extension of the vertex algebra by its
edge bimodule. Use a multiplicative linear map $M$ with witnessed
inverse. The forward map uses $P$ on vertices and $p_{ui}p_{vj}$
on ordered edges. Transposes are inverses by the ordered version
of the edge calculation. The two incidence products follow by
row collisions and idempotence.

In reverse the inverse is multiplicative by substituting inverse
images of two arguments and applying $M^{-1}$. Both maps preserve
the unit since $M(1)$ acts as the identity on all images and
$MM^{-1}=I$. Each $r_{ij}=[e_i,r_{ij}]$ maps into the edge span
because the vertex quotient is commutative. Thus the maps on that
quotient give a vertex permutation $P$, while the edge restrictions
$W,W'$ are inverse. For an edge $ij$ the entry
$w_{ab}=W_{(a,b),(i,j)}$ satisfies
\[
 (p_{ai}-1)w_{ab}=(p_{bj}-1)w_{ab}=0
\]
by left and right multiplication. For a nonedge $uv$ this gives
$p_{ui}p_{vj}w_{ab}=0$ for every target edge $ab$. Use the
diagonal entry of $W'W$ to obtain the mismatch. The inverse map
gives the converse.

Even the bare multiplication tensor works in this case. An isotopy
$f(x)g(y)=h(xy)$ with all three maps invertible gives
$h(x)=f(x)b=a g(x)$ for $a=f(1)$ and $b=g(1)$. Left multiplication
by $a$ has inverse $g h^{-1}$ and right multiplication by $b$
has inverse $f h^{-1}$. Evaluating at one gives the corresponding
unit inverses. For example $ac=1$ with $c=gh^{-1}(1)$, and
$L_a(ca-1)=0$ implies $ca=1$ by the named linear inverse.
Now $h(xy)=h(x)b^{-1}a^{-1}h(y)$, so $x\mapsto (ab)^{-1}h(x)$
is multiplicative with inverse $y\mapsto h^{-1}(ab y)$.
Conversely take three copies of an algebra isomorphism.

\subsection{Removing the shared changes of basis}

It remains to check that replacing the linked maps above by three
independent maps preserves the degree bounds. This is where a
decision reduction could otherwise lose proof information.
We give the argument for the identity blocks and the successive
partition removals of \cite[Lemma~2.2 and Theorem~4.1]{FGS}.

Each of the four data sets is one three-slot tensor, with repeated
maps possibly occurring in inverse-transpose form. For example a
Lie representation is the evaluation map $L\otimes V\to V$,
the edge inclusion has two equal vertex maps, and multiplication
uses two equal inputs and a dual output in covariant coordinates.
Start with a partitioned tensor, with a separate block for the
data in each of the three directions. Add one scalar coordinate
per direction and put a one at their joint position. To impose
an inverse-transpose relation between two maps use an identity
matrix in those blocks and the third scalar slot. To impose equality
between two maps, link both by such identities to a fresh block
in the third direction. Use distinct auxiliary blocks for distinct
equalities. All unspecified entries are zero. The product of the
three scalar maps is one. Multiplying each axis map by the inverse
of its scalar map normalizes all three, preserving the action by
that product equation. The identities now give exactly the required
links, by multiplication with the named inverses. Conversely extend
by the required copies and inverse transposes and take scalar maps
one. The number of blocks used here is absolute.

\paragraph{One partition removal.}
View each slice as a collection of maps from column vertices to
row vertices, according to the remaining partitions, with one
arrow per block per slice. Write $A(z)$ for the resulting linear
pencil. Suppose the label space is partitioned into blocks $U_i$
of dimensions $p_i$. For row and column dimensions $m,n$ put
$r=1+\min(m,n)$ and $r_i=2^{i-1}r$. Let $N_i$ be supported on the
first row and column vertices with dimensions $1,p_i$ and pencil
$z_i^{\mathsf T}$, where $z_i$ is the $i$th block of $z$.
Enlarge these vertices by direct sum and forget the label partition:
\[
 \mathcal A=A\oplus\bigoplus_i N_i^{\,r_i}.
\]
This is the identity-marker array of \cite[Eq.~(32)]{FGS}, up to
coordinate ordering. Write $\mathcal B$ for the other array.
The enlarged equations in pencil notation are
$P\mathcal A(z)=\mathcal B(Zz)Q$ for all coordinate vectors $z$.
The row and column maps $P,Q$ are vertexwise. The label map $Z$
is unrestricted. This notation follows from the cubic equations
by transpose and multiplication with witnessed inverses. A
partitioned solution extends by using the identity on marker rows
and $(Z_i^{\mathsf T})^{-1}$ on the corresponding columns.
We prove the reverse simulation.

\paragraph{Recovering the label blocks.}
Work first over the algebraic closure. Vertexwise conjugation by
$P,Q$ identifies the fixed endomorphism algebras of the two enlarged
diagrams. Indeed all arrow commutations transport by the pencil
equations and the inverse label map, with degree bounded independently
of the number of arrows. This gives mutually inverse unital algebra
maps $\Psi,\Psi^{-1}$ by inserting the inverse identities.
For a finite-dimensional algebra $E$ in characteristic zero its
radical is the kernel of
$(a,b)\mapsto\operatorname{tr}(L_{ab}\mid E)$. On a composition
series of the regular module the radical acts by zero on each
factor, and each split matrix factor contributes a positive
integer multiple of its nondegenerate trace pairing. The identity
$L_{\Psi(a)\Psi(b)}=\Psi L_{ab}\Psi^{-1}$ therefore transports the
radical equations by testing against a basis using the inverse.
As in the exterior-square calculation we get a permutation
matrix on the centres of the semisimple quotients.

The centre coordinates here are the isotypic projectors, one per
indecomposable type, by the endomorphism quotient argument of
Theorem~\ref{thm:quiverdegree}. Taking the trace of a projector at
each vertex shows that a permutation entry vanishes if the total
dimensions there disagree. Indeed the radical has zero vertex
traces, as each of its elements is nilpotent. The trace vanishing
is a fixed linear identity, so no inference about a variable
nilpotent is needed.

Each $N_i$ has scalar endomorphisms, and there are no nonzero
maps between different $N_i$: compare the pencils on one label
block at a time. The total multiplicity of $N_i$ lies in
$[r_i,r_i+r-1]$ since each data copy uses at least one row and
one column. The intervals are disjoint. Each marker type has
at least $r$ dimensions at both distinguished vertices, whereas
a type contributed only by data cannot. Thus each marker type
must match itself, with exactly the same multiplicity. A discrepancy
gives a constant-degree contradiction, in which case a substitution
of constants for the desired variables suffices.

Take the projector $D$ onto a single source copy of $N_i$. The
image $\Psi(D)$ is supported modulo the radical in the target
$i$th factor by multiplication with the full isotypic projector.
Its compression to that isotypic summand is $C\otimes I_{N_i}$
since the endomorphism ring of $N_i$ is the ground field. Here
$\operatorname{tr} C=1$ by vertex trace on the first row vertex.
For $e_j$ outside $U_i$ transport
$\mathcal A(e_j)D_{\rm col}=0$ to
$\mathcal B(Ze_j)\Psi(D)_{\rm col}=0$.
Compress between the target marker summands. The result is
$C\otimes (Ze_j)_i^{\mathsf T}=0$. Sum diagonal multiplicity
entries to obtain $(Ze_j)_i=0$. The same argument gives block
diagonality of the inverse.

\paragraph{Cancellation in bounded degree.}
Split off \emph{all} marker copies, including those already in the
data, leaving residual diagrams $A_0,B_0$. Write $F,G$ for the
vertexwise maps and their inverse, and $a,b$ for their compressions
between the residual diagrams. Then
\[
 ab=1-E_B,\quad ba=1-E_A,\qquad
 E_B=\pi_{B_0}F\iota_{A_M}\pi_{A_M}G\iota_{B_0},
\]
where $A_M$ denotes the full marker sum, $\pi,\iota$ are projections
and inclusions, and $E_A$ is obtained by reversing roles. We have
$E_A^2=E_B^2=0$. Indeed an ordinary diagram map from a marker
through a residual diagram back to a marker is zero. Different types
have zero Hom, and a nonzero scalar composition on one type would
split off a copy. This is a bilinear identity on fixed Hom spaces.
In the middle of the displayed square the relabellings are $Z,Z^{-1}$.
Move each relabelling onto the marker by the explicit column twist
$(Z_i^{\mathsf T})^{-1}$ and its inverse. The two factors then
satisfy ordinary Hom equations with the same residual diagram, so
the bilinear identity applies and the outer twists can be restored.
All projected intertwining equations used here follow by composing
with constant inclusions and projections.

Thus $b(1+E_B)=(1+E_A)b$ is a two-sided inverse of $a$ since
$(1-E)(1+E)=1-E^2$. It is an inverse intertwiner by the forward
equation and the two inverse identities. Reinsert exactly the data
copies by the explicit twists. Their counts agree after subtracting
the added multiplicities. This gives polynomial substitutions of
bounded degree for the desired data maps and their inverses.

These substitutions are available over the ground field. To split
the marker copies already present in the data, pair
$\operatorname{Hom}(N_i,A)$ with $\operatorname{Hom}(A,N_i)$ by
composition into the scalars. A nonzero pairing splits a copy.
After all possible splittings the remaining pairing is zero and
stays zero after scalar extension by linear base change. The same
applies to $B$. Thus the actual compression maps are defined over
the ground field. Bounded-degree consequences used in their
verification descend as in Theorem~\ref{thm:quiverdegree}.

Apply this step on each axis having a nontrivial partition.
Previously unpartitioned axes stay unpartitioned when their first
block grows. There are at most three steps and the original block
counts are fixed. Hence polynomial size of the arrays and constant
degree of the simulations are preserved under composition.
This proves Theorem~\ref{thm:graphpaths}.

\begin{corollary}\label{cor:graphtransfer}
Over each characteristic-zero field there are graph pairs of
unbounded order $N$ on which all four ordinary tensor encodings
of Theorem~\ref{thm:graphpaths} require PC degree $\Omega(N)$.
\end{corollary}
\begin{proof}
Use the inconsistent parity instances and their pairs $G_0,G_b$
from Theorem~\ref{thm:parity}. The graphs have no isolated
vertices, the same edge count and two isolated edge components.
Their diagonal and adjacency tensors require degree $\Omega(N)$.
A refutation of degree $d$ on any one of the four encodings gives
a graph refutation of degree $O(d+1)$ and hence a refutation of
the diagonal and adjacency pair of degree $O(d+1)$, by the two
directions just proved. This gives the lower bound. The parameter
here is graph order, since some of the encodings enlarge the side
length.
\end{proof}

For graphs with isolated vertices one can perform a common
preprocessing before the four constructions. An isolated target
vertex $u$ cannot be matched to a nonisolated $i$: choose a
neighbour $j$ and sum $p_{ui}p_{vj}=0$ over $v$ to obtain
$p_{ui}=0$. The reverse direction gives the other zero block.
Unequal isolate counts now contradict the sums in characteristic
zero, and equal counts allow restriction to the nonisolated
vertices. In the other direction extend by any fixed bijection
on the isolates. Edgeless graphs of equal order are already
isomorphic.

\clearpage
\begingroup
\small\raggedright

\endgroup
\end{document}